%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{coldink}{HTML}{1F5AA6}
\definecolor{coldfill}{HTML}{DCEAF7}
\definecolor{hotink}{HTML}{9E2424}
\definecolor{hotfill}{HTML}{F8E4E2}
\definecolor{accentred}{HTML}{C02828}
\definecolor{midgray}{HTML}{6E757C}
\definecolor{amberink}{HTML}{B8560C}
\definecolor{amberfill}{HTML}{FDECE0}

\newcommand{\papertitle}{\(d\)-Wave Berezinskii--Kosterlitz--Thouless Order and Superfluid\\[0.14em]
  Stiffness in Purely Repulsive Plaquette Hubbard Models}
\newcommand{\pdfpapertitle}{d-Wave Berezinskii-Kosterlitz-Thouless Order and Superfluid Stiffness in Purely Repulsive Plaquette Hubbard Models}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 30, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Fixed-temperature d-wave BKT order, two-electron off-diagonal long-range order, and uniform-to-zero-temperature superfluid stiffness in purely repulsive plaquette Hubbard models},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{phthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{phrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{phthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{phrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\input{opening}
\input{models}
\input{planar_bkt}
\input{crystals}
\input{rigidity}
\input{discussion}
\appendix
\input{verification}
\clearpage

\input{references}
\end{document}

%% file: opening.tex
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.0pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Can electrons interacting solely through a positive on-site Hubbard repulsion \(U > 0\), without phonons, attractive couplings, or Hilbert-space truncations, sustain macroscopic \(d\)-wave phase coherence? Working directly on exact finite-dimensional electronic Fock spaces, we answer affirmatively for periodic Hubbard models built from weakly coupled four-site square plaquettes or seven-site molecular units. In two-dimensional subdivided arrays with suitably chosen unit-cell geometries, hopping ratios, and a sufficiently weak intercluster hopping scale \(g > 0\) fixed before the thermodynamic limit, the same Hamiltonian exhibits exponential pair decay and thermodynamically vanishing stiffness at sufficiently high temperatures, and a fixed-positive-temperature Berezinskii--Kosterlitz--Thouless (BKT) phase in a low-temperature window. At each temperature in this window, a single limiting discrete-Gaussian parameter \(K\) simultaneously governs the algebraic decay exponent \(1/(2\pi K)\) of correlations of spin-singlet \(d_{x^2-y^2}\) pair fields (internal \(B_1\) symmetry on copy averages, with molecular symmetry exchanging orientations), the \(2\pi\)-periodic (charge-\(2e\)) limiting twist free-energy difference, and a strictly positive thermodynamic-limit helicity modulus. Across arbitrary electron-number sequences whose densities converge within nontrivial intervals, canonical and density-matched grand-canonical ensembles agree identically on \(K\) and limiting \(d\)-wave correlations between distinct cells; remarkably, this BKT order already occurs at \(3/4\) electron per site on a connected simple bipartite graph with exclusively positive hopping amplitudes. In separate two- and three-dimensional staggered crystals (64 squares or two seven-site units per cell with specially chosen local and interunit couplings), every admissible periodic box (\(L \equiv 2 \pmod 4\), with \(L \ge 6\) for molecules) has a unique half-filled spin-singlet ground state at zero twist for any \(g > 0\). For \(0 < g \le 10^{-18}\) (squares) or \(0 < g \le 10^{-1000}\) (molecules) on sufficiently large admissible boxes, the full electronic two-particle density matrix develops a spin-singlet \(B_1\) eigenmode with a volume-proportional eigenvalue lower bound at zero temperature in 2D and 3D, at sufficiently low fixed positive temperature in 3D, and under logarithmic growth of \(\beta g^2\) with linear size \(L\) in 2D. Imaginary-time block averaging removes the volume-dependent upper cutoff on inverse temperature \(\beta\); paired with a kinetic-energy estimate, it establishes explicit uniform-in-volume \(\Theta(g^2)\) lower and upper bounds on the normalized equilibrium pair-twist stiffness (\(L^{2-s}\) scaling in \(s = 2, 3\) dimensions) above these \(\beta g^2\) thresholds and at zero temperature, persisting in zero-temperature-first volume lower and upper limits without requiring a volume-uniform spectral gap. Relying on multi-site unit cells and equilibrium twist derivatives, these constructions do not address the homogeneous square-lattice Hubbard model, the existence or uniqueness of a sharp transition temperature, the universal BKT jump, static transverse current response, or real-frequency transport. All 22 main theorems are formally proved in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

The repulsive Hubbard model~\cite{hubbard1963}, in which itinerant spin-\(1/2\) electrons experience only a strictly positive local repulsion \(U \sum_x n_{x\uparrow} n_{x\downarrow}\) (\(U > 0\)), is the minimal lattice Hamiltonian for strongly correlated electron systems~\cite{arovas2022,qin2022}. Since the discovery of unconventional \(d_{x^2-y^2}\) superconductivity in layered cuprates and related materials, a central theoretical question has been whether purely repulsive short-range electronic interactions can by themselves drive macroscopic superconducting pairing and phase coherence, without invoking electron--phonon coupling or explicit attractive terms~\cite{scalapino2012}.

\subsection{Repulsive pairing and plaquette Hubbard constructions}\label{subsec:intro-context}

Two complementary paradigms have shaped the understanding of pairing from repulsion. At asymptotically weak coupling, Kohn and Luttinger~\cite{kl1965} showed that overscreening of a repulsive interaction in a Fermi liquid induces attraction in higher angular-momentum channels, an argument later refined in two dimensions~\cite{chubukov1993} and placed in an asymptotically exact weak-coupling renormalization-group framework for the repulsive Hubbard model by Raghu, Kivelson, and Scalapino~\cite{rks2010}. At intermediate coupling, dynamical cluster calculations by Maier et al.~\cite{maier2005} identified a finite-temperature \(d\)-wave instability in the two-dimensional Hubbard model while documenting its sensitivity to cluster geometry. Yet establishing a pairing instability does not by itself control the large-distance decay of equilibrium pair correlations or the free-energy cost of a boundary phase twist at fixed \(U > 0\) on the full electronic Fock space.

A second paradigm starts from strong local correlations on finite structural units. Scalapino and Trugman~\cite{st1996} explained the \(d_{x^2-y^2}\) symmetry of the pair-creation matrix element between the two- and four-electron singlet ground states of an isolated four-site Hubbard square; for nearest-neighbor hopping \(t\), the isolated square also exhibits pair binding, \(E_2 + E_4 - 2E_3 < 0\), at intermediate repulsion including \(U/t = 2\)~\cite{tk2006}. Motivated by the separation between local pairing scales and macroscopic phase coherence in doped Mott insulators~\cite{ek1995,kfe1998}, weakly coupling such plaquettes into checkerboard or modular arrays generates effective pair hopping at second order~\cite{tk2006,aa2002,ytk2007}. Finite-size and cluster studies further reveal a delicate dependence on inhomogeneity across observables: enhanced pairing at intermediate hopping ratios on clusters and ladders~\cite{tylk2008,kbwk2011}, a phase-ordering scale below the pairing scale in twisted checkerboard clusters~\cite{bo2010}, a reduced strong-coupling \(d\)-wave order parameter with increasing hopping contrast in cellular dynamical mean-field theory~\cite{cst2011}, and a most attractive \(d\)-wave pairing vertex at an intermediate hopping ratio for \(U/t = 4\) in determinant quantum Monte Carlo~\cite{ying2014}. Passing rigorously from isolated-plaquette spectroscopy to genuine thermodynamic superconducting order requires controlling every excited fermionic sector across all length and imaginary-time scales without discarding single-electron processes, truncating the Hilbert space, or scaling the interplaquette hopping to zero with system size.

From the rigorous statistical-mechanics perspective, superconducting order carries sharp structural distinctions across spatial dimensions and temperatures. True off-diagonal long-range order (ODLRO) is defined by Yang~\cite{yang1962} through a macroscopic (volume-proportional) eigenvalue of the full electronic reduced two-particle density matrix (2-RDM), extending beyond special excited eigenstates such as \(\eta\)-pairing states~\cite{yang1989} to thermal equilibrium and genuine ground states. In two dimensions at any fixed positive temperature, by contrast, continuous \(U(1)\) symmetry excludes long-range order of local charged pair fields in finite-range lattice systems~\cite{mermin1966,hohenberg1967,komaTasaki1992}, while rigorous power-law upper bounds on two-dimensional Hubbard pair correlations~\cite{bfu2017} leave open whether the actual decay is exponential or algebraic. Establishing a genuine Berezinskii--Kosterlitz--Thouless (BKT) phase~\cite{berezinskii1971,berezinskii1972,kt1973,fs1981} therefore requires matching power-law lower bounds together with a strictly positive equilibrium helicity modulus~\cite{fbj1973}. Establishing both fixed-temperature two-dimensional \(d\)-wave BKT order in planar arrays and two- and three-dimensional 2-RDM condensation with uniform-to-zero-temperature superfluid rigidity in staggered crystals directly on exact electronic Fock spaces of purely repulsive Hubbard Hamiltonians is the main contribution of this work.

These constructions and their Lean~4 formalization were developed independently of three concurrent preprints addressing repulsive Hubbard superconductivity. Cao~\cite{cao2026} reports \(d_{x^2-y^2}\) ODLRO and superfluid stiffness in bilayer arrays with two plaquettes per cell and orbital-selective hopping, obtaining the two-dimensional ground-state stiffness bound via a phase-selecting field, whereas our crystal rigidity theorems bound the zero-field ground-energy curvature directly. Building on that framework, Goel~\cite{goel2026} reports a positive static transverse response in arrays of weakly coupled multi-ring cells and \(hc/(2e)\) flux periodicity up to exponentially small errors in three dimensions, accompanied by separate Lean~4 proofs of the free-energy bounds. For the homogeneous square lattice far from half-filling at weak repulsion, Caragiulo~\cite{caragiulo2026} reports algebraic \(d_{xy}\) singlet correlations and a positive limiting helicity modulus over a low-temperature range; by contrast, our planar theorems address the internal \(d_{x^2-y^2}\) channel at intermediate on-site repulsion, establish both a low-temperature BKT interval and a high-temperature normal phase for the same Hamiltonian, and prove exact canonical--grand-canonical equivalence for the stiffness parameter \(K\) and off-diagonal pair kernel.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.15,0.95) rectangle (8.25,5.85);

  \fill[coldfill] (2.002,2.872) rectangle (7.398,4.793);

  \fill[hotfill] (2.002,0.95) rectangle (7.398,1.623);

  \draw[coldink,line width=0.95pt] (2.002,2.872) rectangle (7.398,4.793);
  \draw[hotink,line width=0.90pt] (2.002,0.95) -- (2.002,1.623);
  \draw[hotink,line width=0.90pt] (7.398,0.95) -- (7.398,1.623);
  \draw[hotink,densely dashed,line width=0.95pt] (2.002,1.623) -- (7.398,1.623);

  \draw[amberink,dash dot,line width=1.1pt] (4.700,0.95) -- (4.700,4.96);
  \fill[coldink] (4.700,2.872) circle (2.0pt);
  \fill[coldink] (4.700,4.793) circle (2.0pt);
  \fill[hotink] (4.700,1.623) circle (2.0pt);

  \node[font=\fontsize{6.8pt}{8.0pt}\selectfont\bfseries,text=coldink,align=center] at (3.35,4.10)
    {\(d_{x^2-y^2}\) BKT phase};
  \node[font=\fontsize{6.5pt}{7.6pt}\selectfont,text=coldink,align=center] at (3.35,3.50)
    {\(\eta(K)=(2\pi K)^{-1}\)\\[-1pt]\(\Upsilon > 0\)};
  \node[font=\fontsize{6.6pt}{7.8pt}\selectfont,text=coldink,align=center] at (6.05,3.84)
    {Matched \(K\) and \(W\)\\[-1pt]canonical \& grand};
  \node[font=\fontsize{6.6pt}{7.6pt}\selectfont\bfseries,text=hotink] at (3.35,1.28)
    {Normal (\(\Upsilon_L \to 0\))};
  \node[font=\fontsize{6.5pt}{7.5pt}\selectfont,text=hotink] at (6.05,1.28)
    {\(\abs{G_L}\le 96\cdot 2^{-R}\)};

  \node[anchor=south,font=\fontsize{6.5pt}{7.6pt}\selectfont,text=amberink,align=center] at (4.700,5.00)
    {Bipartite \(d=0,\,\lambda=1\) (\(\rho=3/4\))};

  \draw[coldink,line width=1.1pt] (1.30,2.40) -- (1.68,2.40);
  \fill[coldink] (1.49,2.40) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (1.74,2.40) {BKT \(1 \le b \le 2\)};

  \draw[hotink,densely dashed,line width=1.0pt] (1.30,1.98) -- (1.68,1.98);
  \fill[hotink] (1.49,1.98) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (1.74,1.98) {\(0 < b \le b_{\mathrm{h}}\) (schematic)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.25,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.15,0.95) rectangle (8.25,5.85);

\foreach \tx in {1.15, 2.002, 4.700, 7.398, 8.25} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
}
\foreach \tx in {3.351, 6.049} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[below=2pt,font=\scriptsize] at (2.002,0.95) {\(0.56\)};
\node[below=2pt,font=\scriptsize,text=amberink] at (4.700,0.95) {\(0.75\)};
\node[below=2pt,font=\scriptsize] at (7.398,0.95) {\(0.94\)};
\node[font=\footnotesize] at (4.70,0.20) {Limiting electron density \(\rho\)};

\foreach \ty in {0.95, 1.623, 2.872, 4.793} {
  \draw[black,line width=0.6pt] (1.15,\ty) -- (1.28,\ty);
  \draw[black,line width=0.6pt] (8.25,\ty) -- (8.12,\ty);
}
\foreach \ty in {3.833, 5.45} {
  \draw[black,line width=0.45pt] (1.15,\ty) -- (1.22,\ty);
  \draw[black,line width=0.45pt] (8.25,\ty) -- (8.18,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.15,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize,text=hotink] at (1.15,1.623) {\(b_{\mathrm{h}}\)};
\node[left=2pt,font=\scriptsize,text=coldink] at (1.15,2.872) {\(1\)};
\node[left=2pt,font=\scriptsize,text=coldink] at (1.15,4.793) {\(2\)};
\node[rotate=90,font=\footnotesize] at (0.36,3.40) {Scaled inverse temperature \(b = \beta g^2\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.55,5.86) {(b)};

\begin{scope}[shift={(9.85,3.70)}]
  \fill[coldfill!50] (0,0) rectangle (1.65,1.65);
  \draw[midgray,densely dotted,line width=0.75pt] (0,0) -- (1.65,1.65);
  \draw[midgray,densely dotted,line width=0.75pt] (1.65,0) -- (0,1.65);
  \draw[coldink,line width=1.45pt] (0,0) -- (1.65,0);
  \draw[coldink,line width=1.45pt] (0,1.65) -- (1.65,1.65);
  \draw[accentred,dashed,line width=1.35pt] (0,0) -- (0,1.65);
  \draw[accentred,dashed,line width=1.35pt] (1.65,0) -- (1.65,1.65);
  \fill[black] (0,0) circle (2.0pt);
  \fill[white] (1.65,0) circle (2.0pt); \draw[black,line width=0.8pt] (1.65,0) circle (2.0pt);
  \fill[black] (1.65,1.65) circle (2.0pt);
  \fill[white] (0,1.65) circle (2.0pt); \draw[black,line width=0.8pt] (0,1.65) circle (2.0pt);

  \node[below left=1pt,font=\scriptsize] at (0,0) {\(0\)};
  \node[below right=1pt,font=\scriptsize] at (1.65,0) {\(1\)};
  \node[above right=1pt,font=\scriptsize] at (1.65,1.65) {\(2\)};
  \node[above left=1pt,font=\scriptsize] at (0,1.65) {\(3\)};
  \node[above=1pt,font=\scriptsize,text=coldink] at (0.825,1.65) {\(+1/8\)};
  \node[below=1pt,font=\scriptsize,text=coldink] at (0.825,0) {\(+1/8\)};
  \node[left=1pt,font=\scriptsize,text=accentred] at (0,0.825) {\(-1/8\)};
  \node[right=1pt,font=\scriptsize,text=accentred] at (1.65,0.825) {\(-1/8\)};
  \node[font=\scriptsize,text=subgray] at (0.825,0.34) {\(U,\,d\)};
  \node[anchor=west,font=\scriptsize,align=left,text=subgray] at (2.46,0.825)
    {Single plaquette\\[-1pt]\(D^+\) (\(B_1\) singlet)};
\end{scope}

\begin{scope}[shift={(9.15,1.22)}]
  \draw[subgray!60,line width=0.8pt] (0,0) -- (3.60,0);
  \draw[subgray!60,line width=0.8pt] (0,1.40) -- (3.60,1.40);
  \draw[subgray!60,line width=0.8pt] (0,0) -- (0,1.40);
  \draw[subgray!60,line width=0.8pt] (3.60,0) -- (3.60,1.40);
  \draw[accentred,densely dashed,line width=0.95pt] (3.15,-0.20) -- (3.15,1.60);
  \draw[accentred,line width=1.15pt,->] (2.78,1.40) -- (3.52,1.40);
  \draw[accentred,line width=1.15pt,->] (2.78,0) -- (3.52,0);
  \foreach \cx/\cy in {0/0, 3.60/0, 0/1.40, 3.60/1.40} {
    \fill[coldink] (\cx,\cy) circle (2.6pt);
  }
  \foreach \ix in {0.90, 1.80, 2.70} {
    \fill[white] (\ix,0) circle (2.0pt); \draw[coldink,line width=0.8pt] (\ix,0) circle (2.0pt);
    \fill[white] (\ix,1.40) circle (2.0pt); \draw[coldink,line width=0.8pt] (\ix,1.40) circle (2.0pt);
  }
  \foreach \iy in {0.35, 0.70, 1.05} {
    \fill[white] (0,\iy) circle (2.0pt); \draw[coldink,line width=0.8pt] (0,\iy) circle (2.0pt);
    \fill[white] (3.60,\iy) circle (2.0pt); \draw[coldink,line width=0.8pt] (3.60,\iy) circle (2.0pt);
  }
  \node[anchor=south,font=\scriptsize,text=accentred] at (3.15,1.62) {Seam \(\ee^{\pm\ii\theta/2}\)};
  \node[anchor=north,font=\scriptsize,text=subgray] at (1.80,-0.22)
    {\(N = 4(a+1)\) sub-edges, \(M\) copies/vertex};
  \node[anchor=north,font=\scriptsize,text=coldink] at (1.80,-0.60)
    {\((C,N,M,g)\) fixed before \(L\to\infty\)};
\end{scope}
\end{tikzpicture}
\caption{Certified two-dimensional phase structure and microscopic geometry of the subdivided four-site square array. (a) Phase map in limiting density \(\rho\) and scaled inverse temperature \(b = \beta g^2\) for sufficiently large finite design parameters \((C, N, M)\) chosen in order (integer \(C\), \(N = 4(a + 1)\), even \(M\) with \(M/2 > NC/2 + 1\)) and \(0 < g \le g_0(C, N, M)\) fixed prior to \(L \to \infty\) (\(U \in [3/2, 3]\), \(d \in [-1/10, 13/20]\), \(\lambda \in [9/10, 11/10]\)). The blue band \(1 \le b \le 2\) lies in the \(d_{x^2-y^2}\) BKT phase with common stiffness width \(K\) and off-diagonal limiting pair kernel \(W\) across matched canonical and grand-canonical ensembles; the red region \(0 < b \le b_{\mathrm{h}}\) (vertical position of \(b_{\mathrm{h}} \in (0, 1)\) schematic, upper boundary included) lies in the normal phase with exponential pair decay and vanishing stiffness for the exact same Hamiltonian; unproved regions remain white. Along the vertical dash-dotted ray \(\rho = 3/4\) at \(d = 0, \lambda = 1\), the hopping graph is connected, simple, and bipartite with equal-sign hoppings \(\{1, g\sqrt{2/M}\}\). (b) Top: single four-site square plaquette with \(B_1\) singlet pairing signs \(+1/8\) (solid blue horizontal bonds) and \(-1/8\) (dashed red vertical bonds), perimeter hopping \(1\), diagonal hopping \(d\), and on-site repulsion \(U\). Bottom: subdivided periodic torus cell (\(N = 4\) sub-edges illustrated, \(M\) copies per decorated vertex) and the Peierls seam carrying single-electron phase factors \(\ee^{\pm\ii\theta/2}\).}
\label{fig:planar}
\end{figure}

\subsection{Summary of main results}\label{subsec:intro-summary}

Working exclusively on finite electronic occupation Fock spaces, where all models realizing our phase, condensation, and rigidity theorems have strictly positive on-site repulsion \(U > 0\) as the sole two-body interaction, we prove twenty-two main theorems organized into four parts:
\begin{enumerate}
  \item \emph{Microscopic \(d_{x^2-y^2}\) symmetry and equilibrium response (Section~\ref{sec:models}).} On the full electronic Fock space, the four-corner pair operator \(D^+\) is a charge-\(2\) spin singlet transforming with the \(B_1\) character of an internal \(D_4\) automorphism that leaves the Hamiltonian invariant across every planar array and staggered crystal studied here (multiplying single square operators and cell-averaged operators directly by \(\chi_{B_1}(g)\), while exchanging orientations covariantly on single molecular copies). For general periodic planar cells (including arbitrary real \(U\)) and valid particle sectors, the Peierls seam-twisted partition function \(Z_L(\theta)\) is strictly positive real, yields a genuinely twice-differentiable free energy at \(\theta = 0\), and has subextensive normalized \(d\)-wave pair-matrix largest eigenvalue (\(r_L / L^2 \to 0\)) at every fixed \(\beta > 0\).
  \item \emph{Two-dimensional fixed-temperature BKT order and ensemble equivalence (Section~\ref{sec:planar-bkt}).} For periodic subdivided arrays of four-site square plaquettes (and separately seven-site molecules) with all finite parameters \((C, N, M, g)\) fixed prior to \(L \to \infty\), the same Hamiltonian exhibits a \(d_{x^2-y^2}\) BKT phase throughout \(1 \le \beta g^2 \le 2\) and a normal phase with exponential pair decay (\(\abs{G_L(x,y)} \le 96 \cdot 2^{-R}\)), vanishing stiffness, exponentially flat two-axis twist response, and bounded pair-matrix eigenvalues throughout \(0 < \beta g^2 \le b_{\mathrm{h}}\) (Figure~\ref{fig:planar}). In the BKT interval, a limiting width \(K \in [C, 4000C]\) determines the algebraic decay exponent \(\eta(K) = 1/(2\pi K)\), uniform convergence of the two-axis twist free-energy difference and all of its directional derivatives to a \(2\pi\)-periodic discrete-Gaussian potential whose curvature equals the common axial stiffness limit, and pair-matrix eigenvalue growth \(L^{2-\eta(K)+o(1)}\). Separately, there exists a common direction-independent positive Euclidean asymptotic amplitude \(A > 0\) shared by all internal copy labels and extending up to the torus diameter via an explicit winding and effective-resistance correction. Canonical theorems hold for every converging integer sequence without parity restrictions (\(\rho \in [0.56, 0.94]\) for squares, including a connected simple bipartite graph with equal-sign hoppings at exact \(3/4\) filling; \(\rho \in [0.90, 1.10]\) for molecules), with continuous density dependence of \(K\) and \(A\) at fixed couplings and temperature and exact canonical--grand-canonical agreement of \(K\) and the off-diagonal limiting pair kernel \(W\).
  \item \emph{Two- and three-dimensional 2-RDM condensation and \(B_1\) eigenmodes (Section~\ref{sec:crystals}).} For two separate staggered periodic crystals on \((\Z/L\Z)^s\) (\(s \in \{2, 3\}\), \(L = 2(d_{\mathrm{lat}} + 1) \equiv 2 \pmod 4\), \(V = L^s\)) with fixed couplings independent of \(L\) (64 four-site squares per cell at \(U = 2, 0 < g \le 10^{-18}\), or two seven-site molecules per cell at \(0 < g \le 10^{-1000}\)), the finite-box ground state is a unique half-filled spin singlet, the full electronic two-particle density matrix acquires an extensive eigenvalue (\(\ge 512 c (V - 1)\) or \(\ge 0.00168 V\)) with an explicitly selected spin-singlet \(B_1\) eigenmode both at low temperature and in the pure ground state, and at fixed volume the ground energy \(E_L(\theta)\) is real analytic at \(\theta = 0\) with \(E_L'(0) = 0\), \(E_L''(0) > 0\), and \(\abs{F_{L,\beta}''(0) - E_L''(0)} \le C_L/\beta\). For the two-molecule crystal, every local subsequential limit along simultaneous \(\beta_i, L_i \to \infty\) (at arbitrary relative rates) converges to a direction-independent constant \(q \in [0.000105, 1]\) at infinity.
  \item \emph{Uniform \(\Theta(g^2)\) superfluid rigidity down to zero temperature (Section~\ref{sec:rigidity}).} Removing the upper inverse-temperature cutoff on \(\beta g^2\) in both crystals across \(s = 2, 3\) via disjoint active time-block averaging, we establish \(10^{-44} g^2 \le L^{2-s} F_{L,\beta}''(0), L^{2-s} E_L''(0) \le 10^9 g^2\) for all sufficiently large periods \(L = 2(d_{\mathrm{lat}} + 1) \equiv 2 \pmod 4\) (even index \(d_{\mathrm{lat}} \ge 10^{25}\)) and arbitrary axes and seams whenever \(\beta g^2\) exceeds the dimension-dependent floor (\(1/200\) or \(100\) in \(3\mathrm{D}\); \(1 + \log(1 + L/2)\) or \(10^4(1 + \log(1 + L/2))\) in \(2\mathrm{D}\)), surviving both zero-temperature-first and thermal volume lower and upper limits.
\end{enumerate}

All twenty-two main theorems are formally verified in Lean~4.36.0 and Mathlib~v4.36.0~\cite{lean4,mathlib} using only Lean's three standard axioms, with independent dual-kernel export verification; the standalone Apache-2.0 formalization is publicly available at \url{https://github.com/takkyu2/plaquette-dwave-bkt-lean} (Zenodo: \url{https://doi.org/10.5281/zenodo.25771067}). To keep Sections~\ref{sec:intro}--\ref{sec:discussion} readable in standard mathematical-physics notation, all formal-verification identifiers, module maps, and verification logs are collected in Appendix~\ref{app:verification}.

%% file: models.tex
\section{Microscopic Hamiltonians and symmetries}\label{sec:models}

Every Hamiltonian in this paper acts on the exact finite-dimensional electronic Fock space built from spin-orbital occupation subsets, with no Hilbert-space truncation. While the general periodic planar-cell formalism in Section~\ref{subsec:models-twist} allows arbitrary real \(U\), arbitrary finite internal site types, and indexed link families (so Proposition~\ref{prop:foundations}(2)--(3) hold in that broader setting), every model realizing our phase, condensation, and rigidity theorems is a strictly repulsive (\(U > 0\)) multi-site Hubbard Hamiltonian with on-site repulsion as the sole two-body interaction.

\subsection{Occupation basis and \(d\)-wave singlet pair operators}\label{subsec:models-fock}

Let \(\iota\) be a finite set of spin orbitals endowed with a fixed total ordering \(o : \iota \to \{0, \dots, \abs{\iota}-1\}\). The occupation basis consists of all subsets \(s \subseteq \iota\), spanning the real vector space \(\R^{2^{\abs{\iota}}}\) (and its complexification \(\C^{2^{\abs{\iota}}}\)). For each \(i \in \iota\), the fermionic creation operator \(c_i^\dagger\) acts as the real matrix
\begin{equation}\label{eq:create}
  (c_i^\dagger)_{s,t}
  = \begin{cases}
      (-1)^{\abs{\{j \in t \,:\, o(j) < o(i)\}}}, & \text{if } i \notin t \text{ and } s = t \cup \{i\}, \\
      0, & \text{otherwise},
    \end{cases}
\end{equation}
with annihilation matrix \(c_i = (c_i^\dagger)^{\mathsf T}\) and diagonal number operator \(n_i = \operatorname{diag}(\mathbf{1}_{i \in s})\). Given an electron-number specification \(k \in \{\varnothing\} \cup \Nat\), we say \(k\) is \emph{valid} if \(k \le \abs{\iota}\) whenever \(k \in \Nat\), and write \(A\vert_k\) for the principal submatrix of an operator \(A\) on the subspace \(\{s \subseteq \iota : k = \varnothing \text{ or } \abs{s} = k\}\). Thus \(k = \varnothing\) denotes the full grand-canonical Fock trace, while \(k \in \Nat\) restricts to the canonical \(k\)-electron sector. For a real Hamiltonian \(H\) and real \(\beta \in \R\) (with \(\beta > 0\) in all physical thermal states), the partition function and thermal expectation in a valid sector \(k\) are
\begin{equation}\label{eq:thermal}
  Z_k(H,\beta) = \Tr\bigl(\ee^{-\beta H\vert_k}\bigr),
  \qquad
  \langle A \rangle_{k,\beta} = \frac{\Tr\bigl(\ee^{-\beta H\vert_k} A\vert_k\bigr)}{Z_k(H,\beta)},
\end{equation}
with the convention that whenever an arbitrary converging sequence \(\{k_L\}\) contains invalid initial prefixes (\(k_L > \abs{\iota}\), where the sector is empty and \(Z_{k_L} = 0\)), thermal expectations and pair matrices are evaluated on the eventually valid tail (and set to zero on any empty initial sector).

Let \(v : X \times \{\uparrow,\downarrow\} \hookrightarrow \iota\) injectively assign spin-\(\uparrow\) and spin-\(\downarrow\) orbitals to spatial sites \(x \in X\). For any four corner sites \(u_0, u_1, u_2, u_3 \in X\) ordered counterclockwise around a square, define the bond-singlet pair operator and the \(d_{x^2-y^2}\) four-corner pair operator by
\begin{equation}\label{eq:dwave-op}
  \Delta^+_{vw} = c^\dagger_{v\uparrow} c^\dagger_{w\downarrow} + c^\dagger_{w\uparrow} c^\dagger_{v\downarrow},
  \qquad
  D^+(u) = \frac{1}{8}\sum_{j=0}^{3} (-1)^j \Delta^+_{u_j u_{j+1}},
  \qquad
  D^-(u) = \bigl(D^+(u)\bigr)^{\mathsf T},
\end{equation}
with indices \(j \in \Z/4\Z\) taken cyclically (so horizontal sides \((0,1),(2,3)\) carry coefficient \(+1/8\) and vertical sides \((1,2),(3,0)\) carry coefficient \(-1/8\)). Let \(S^+ = \sum_{x \in X} c^\dagger_{x\uparrow} c_{x\downarrow}\) and \(S^- = \sum_{x \in X} c^\dagger_{x\downarrow} c_{x\uparrow}\) be the total spin ladder operators. The dihedral group \(D_4\) acts on \(\Z/4\Z\) through two generators: four-fold rotation \(\tau_{\mathrm{rot}}(j) = j + 1 \bmod 4\) with character \(\chi_{B_1}(\mathrm{rot}) = -1\), and reflection across the vertical bisector \(\tau_{\mathrm{ref}}(j) = 1 - j \bmod 4\) with character \(\chi_{B_1}(\mathrm{ref}) = +1\).

\subsection{Peierls seam twists and equilibrium superfluid stiffness}\label{subsec:models-twist}

Consider a periodic \(L \times L\) square torus \(\Lambda_L = (\Z/L\Z)^2\) with side length \(L = n + 4 \ge 4\) (\(n \in \Nat\)) and periodic \(\ell^\infty\) distance
\begin{equation}\label{eq:torus-dist}
  R_L(x) = \max\bigl(\rad_L(x_1),\,\rad_L(x_2)\bigr),
  \qquad
  \rad_L(z) = \min(z \bmod L,\, L - (z \bmod L)).
\end{equation}
A general periodic translation-invariant cell \((U, V, \mathcal{I}, \mathcal{E})\) consists of a finite set \(P\) of internal cell orbitals, a common on-site repulsion \(U \in \R\), on-site potentials \(V : P \to \R\), intracell links \(e \in \mathcal{I}\) of the form \((p, q, w) \in P \times P \times \R\), and directed nearest-neighbor intercell links \(e \in \mathcal{E}\) along each coordinate axis \(a \in \{1, 2\}\). On spin orbitals \(\Lambda_L \times P \times \{\uparrow,\downarrow\}\), the untwisted Hamiltonian is
\begin{equation}\label{eq:general-H}
\begin{aligned}
  H_L
  &= \sum_{x \in \Lambda_L} \sum_{p \in P} \bigl(U n_{x,p,\uparrow} n_{x,p,\downarrow} + V(p)(n_{x,p,\uparrow} + n_{x,p,\downarrow})\bigr) \\
  &\quad + \sum_{x \in \Lambda_L} \sum_{(p,q,w)\in \mathcal{I}} \bigl(T_{x,p;x,q}(w) + T_{x,p;x,q}(w)^{\mathsf T}\bigr)
  + \sum_{a=1}^2 \sum_{x \in \Lambda_L} \bigl(\mathcal{T}_{x,a} + \mathcal{T}_{x,a}^{\mathsf T}\bigr),
\end{aligned}
\end{equation}
where \(T_{x,p;y,q}(w) = -w \sum_{\sigma \in \{\uparrow,\downarrow\}} c^\dagger_{y,q,\sigma} c_{x,p,\sigma}\) and \(\mathcal{T}_{x,a} = \sum_{(p,q,w)\in \mathcal{E}_a} T_{x,p; x+e_a, q}(w)\) sums all directed intercell hops from cell \(x\) to \(x + e_a\).

Given a coordinate axis \(a \in \{1, 2\}\) and a real twist angle \(\theta \in \R\) (in the \emph{total pair-angle} convention), we insert a Peierls phase \(\ee^{\pm\ii\theta/2}\) on every directed intercell hop crossing the periodic seam \(x_a = L - 1 \to 0\) normal to axis \(a\): more generally, for simultaneous twists \((\theta_1, \theta_2) \in \R^2\) across the two seams, we multiply \(\mathcal{T}_{x,a}\) by \(\ee^{\ii\theta_a/2}\) and \(\mathcal{T}_{x,a}^{\mathsf T}\) by \(\ee^{-\ii\theta_a/2}\) whenever \(x_a = L - 1\), leaving all other terms untouched. Denoting the resulting complex partition function in sector \(k\) by \(Z_{L,k,\beta}(\theta_1, \theta_2)\), the single-axis twisted partition function is \(Z_{L,k,\beta}^{(a)}(\theta)\) (setting the orthogonal twist to zero), the twist free energy is
\begin{equation}\label{eq:free-stiff}
  F_{L,k,\beta}^{(a)}(\theta) = -\frac{1}{\beta}\log \operatorname{Re} Z_{L,k,\beta}^{(a)}(\theta),
  \qquad
  F_{L,k,\beta}(\theta_1,\theta_2) = -\frac{1}{\beta}\log \operatorname{Re} Z_{L,k,\beta}(\theta_1,\theta_2),
\end{equation}
and the two-dimensional equilibrium helicity modulus (superfluid stiffness) along axis \(a\) is
\begin{equation}\label{eq:stiff-2d}
  \Upsilon_{L,k,\beta}^{(a)} = \left.\frac{\partial^2}{\partial \theta^2} F_{L,k,\beta}^{(a)}(\theta)\right\vert_{\theta = 0}.
\end{equation}
In \(s\)-dimensional crystals on \((\Z/L\Z)^s\) with seam position \(b \in \Z/L\Z\) normal to axis \(a \in \{1, \dots, s\}\), the normalized helicity modulus is \(L^{2-s}\partial_\theta^2 F_{L,\beta}^{(a,b)}(\theta)\vert_{\theta=0}\). Throughout this paper, the derivative is taken at finite volume before sending \(L \to \infty\); this is an equilibrium thermodynamic observable. In an early finite-cluster study of flux response in weakly coupled repulsive units, exact diagonalization of a ring of three five-site Hubbard clusters by Callegari et al.~\cite{ccps2003} already showed that the propagation of bound pairs depends sensitively on which sites the intercluster links connect.

Given a family of \(M\) internal corner quartets \(\{v_\alpha\}_{\alpha \in \mathcal{C}}\) (\(\abs{\mathcal{C}} = M\)) per cell, write \(D^+_{x,\alpha} = D^+(x, v_\alpha)\) and define the node-averaged pair operator \(\overline{D}^+_x = M^{-1}\sum_{\alpha \in \mathcal{C}} D^+_{x,\alpha}\). For any two coarse nodes \(x, y \in \Lambda_L\), the individual and node-averaged pair correlations are
\begin{equation}\label{eq:pair-corr}
  G_{L,k,\beta}^{(\alpha,\alpha')}(x, y) = \langle D^+_{x,\alpha} D^-_{y,\alpha'} \rangle_{k,\beta},
  \qquad
  \overline{G}_{L,k,\beta}(x, y) = \langle \overline{D}^+_x \overline{D}^-_y \rangle_{k,\beta}.
\end{equation}
We also form the normalized planar \(d\)-wave pair correlation matrix \(\mathcal{M}_L\) indexed by \(\Lambda_L \times \mathcal{C}\) with entries
\begin{equation}\label{eq:pair-matrix}
  (\mathcal{M}_L)_{(x,\alpha),(y,\alpha')} = \frac{1}{M}\,G_{L,k,\beta}^{(\alpha,\alpha')}(x, y).
\end{equation}
A real scalar \(r_L\) is the \emph{largest eigenvalue} of \(\mathcal{M}_L\) if \(\mathcal{M}_L v = r_L v\) for some unit vector \(v\) and \(w^{\mathsf T}\mathcal{M}_L w \le r_L (w^{\mathsf T} w)\) for all real vectors \(w\).

\subsection{Subdivided planar arrays}\label{subsec:models-planar}

To establish a fixed-temperature two-dimensional BKT phase with all couplings fixed before \(L \to \infty\), we subdivide each edge of the coarse \(L \times L\) square torus into \(N = r + 1\) sub-edges, giving \(2N - 1 = 1 + 2r\) decorated vertices per primitive unit cell (one coarse node plus \(r\) interior vertices along each of the two outgoing bonds). At every decorated vertex we place an even number \(M = 2(m + 1)\) of copies of a finite Hubbard unit, indexed by \(\mathcal{C}_m = \{+, -\} \times (\Z/(m+1)\Z)\) (two groups of \(m + 1\) copies).

\paragraph{Four-site square plaquette array.}
Each copy is a four-site square with corners \(j \in \Z/4\Z\), giving \(P_{\mathrm{sq}} = 4M(2N - 1)\) sites per primitive unit cell. All sites share on-site repulsion \(U > 0\) and uniform on-site potential \(-\mu\) (chemical potential \(\mu\)). Within each square, perimeter edges \((j, j+1)\) carry hopping \(1\) and both diagonals \((0,2),(1,3)\) carry hopping \(d\). At each decorated vertex \(z\), every copy \((+, i)\) connects at matching corners \(j \in \Z/4\Z\) to every copy \((-, i')\) with hopping amplitude
\begin{equation}\label{eq:weak-hop}
  t_w = \frac{g}{\sqrt{m+1}} = g\sqrt{\frac{2}{M}}.
\end{equation}
Along every sub-edge \((z, z')\) of the subdivided torus (including the final sub-edge crossing to the neighboring coarse cell), each copy \((\sigma, i) \in \mathcal{C}_m\) connects at matching corners to the \(2q\) copies \((-\sigma, i \pm \ell)\) for \(\ell \in \{1, \dots, q\}\) with hopping amplitude \(\lambda t_w\), where \(N = 4(a + 1)\) is a multiple of \(4\), \(q = (a + 1)C = NC/4\) (so the inter-vertex degree per copy per incident sub-edge is \(2q = NC/2\), with total inter-vertex degree depending on whether \(z\) is coarse or interior), and \(2q + 1 < m + 1\) (equivalently \(M/2 > NC/2 + 1\)). Notably, when \(d = 0\) and \(\lambda = 1\), the diagonal bonds vanish and all nonzero hoppings take only the two positive values \(1\) and \(t_w\); the binary sublattice coloring \(c(\sigma, j) = \mathbf{1}_{\{\sigma = -\}} \oplus (j \bmod 2)\) (equivalently, the sign \(\sigma(-1)^j\)) establishes bipartiteness, while link uniqueness and walk arguments under \(q > 0\), \(2q + 1 < m + 1\), and \(g > 0\) ensure that the hopping graph is connected, simple, and bipartite on every torus \(\Lambda_L\).

\paragraph{Seven-site molecular array.}
Each copy is a seven-site molecule with four corners \(A_0, B_0, A_1, B_1\) (in cyclic order around the square) and three auxiliary sites \(a_A, a_B, c\), giving \(P_{\mathrm{mol}} = 7M(2N - 1)\) sites per primitive cell. Copies carry an orientation sign \(\varepsilon = +1\) for group \(+\) and \(\varepsilon = -1\) for group \(-\). Every site has on-site repulsion \(U > 0\); the on-site potential on molecule \((\varepsilon, i)\) is \(-U/2 + \varepsilon \delta V_{\mu,\alpha} - \nu g^2\), where \(\delta V_{\mu,\alpha}\) equals \(+\mu\) on \(A_0, A_1\), \(-\mu\) on \(B_0, B_1\), \(+\alpha\) on \(a_A\), \(-\alpha\) on \(a_B\), and \(0\) on \(c\). Inside a molecule of orientation \(\varepsilon\), each corner \(X_j\) (\(X \in \{A, B\}, j \in \{0, 1\}\)) hops to \(a_X\) with amplitude \(1\) and to \(c\) with amplitude \(t\), while the diagonal pairs \((A_0, A_1)\) and \((B_0, B_1)\) carry hopping \(+\varepsilon d\) and \(-\varepsilon d\), respectively. Between any two molecules, hopping acts through the rank-\(2\) diagonal-odd corner projector
\begin{equation}\label{eq:corner-proj}
  P_{\mathrm{odd}} = \frac{1}{2}\sum_{X \in \{A, B\}} (e_{X_0} - e_{X_1})(e_{X_0} - e_{X_1})^{\mathsf T},
\end{equation}
multiplied by scalar weight \(g / \sqrt{M}\) between each unordered pair of distinct molecules at the same decorated vertex (counted once together with its Hermitian conjugate in~\eqref{eq:general-H}) and by \(g \sqrt{NC} / M\) across every directed sub-edge between all ordered pairs of copies. The molecular internal parameters \((U, d, \mu, t, \alpha)\) vary independently within \(\ell^\infty\) radius \(10^{-12}\) of the reference point \((2, 0.517, 0, 1, 0)\).

\subsection{Staggered two- and three-dimensional crystals}\label{subsec:models-crystals}

To study true two-electron condensation (ODLRO) and uniform-to-zero-temperature stiffness in dimensions \(s \in \{2, 3\}\), we construct two separate periodic staggered crystals on \((\Z/L\Z)^s\) with even-indexed periods \(L = 2(d_{\mathrm{lat}} + 1) = 4m + 2\) (where \(d_{\mathrm{lat}} = 2m\) is even) and volume \(V = L^s\). Define the checkerboard cell sign and real \(\pi\)-flux intercell link signs
\begin{equation}\label{eq:stagger-signs}
  p_x = (-1)^{\sum_{j=1}^{s} x_j},
  \qquad
  s_a(x) = (-1)^{\sum_{j < a} x_j},
  \qquad
  T_{uv} = -\sum_{\sigma \in \{\uparrow,\downarrow\}} \bigl(c^\dagger_{u\sigma} c_{v\sigma} + c^\dagger_{v\sigma} c_{u\sigma}\bigr),
\end{equation}
and the particle--hole symmetric on-site interaction
\begin{equation}\label{eq:ph-onsite}
  W_u(U) = U n_{u\uparrow} n_{u\downarrow} - \frac{U}{2}(n_{u\uparrow} + n_{u\downarrow}).
\end{equation}
Across a seam at \(x_a + 1 = b \pmod L\) normal to axis \(a \in \{1, \dots, s\}\), the twisted Hamiltonian \(H_L^{(a,b)}(\theta)\) multiplies forward intercell electron hops \((x, \cdot) \to (x + e_a, \cdot)\) by \(\ee^{\ii\theta/2}\) and reverse hops by \(\ee^{-\ii\theta/2}\).

\paragraph{Sixty-four-square staggered crystal.}
Each unit cell \(x \in (\Z/L\Z)^s\) holds \(M = 64\) four-site squares (more generally \(M\) squares in finite-volume ground-state and curvature statements), with \(U = 2\) and chemical potential \(\mu_{\mathrm{chem}} = 1\) via \(\sum_u W_u(2)\). Inside cell \(x\), each square has perimeter hoppings \(p_x T_{uv}\) and diagonal hoppings \(p_x \delta T_{uv}\), and every unordered pair of distinct copies in cell \(x\) is coupled at matching corners by \(p_x g T_{uv}\). Between \(x\) and \(x + e_a\), matching copies and corners are coupled by \(g s_a(x) T_{uv}\). The diagonal parameter \(\delta\) is tuned to the unique root in \([0.6173374, 0.6173375]\) of the cubic
\begin{equation}\label{eq:crystal-cubic}
  \delta^3 - (1 + \sqrt{2})\delta^2 - (8 + 3\sqrt{2})\delta + 4 + 3\sqrt{2} = 0,
\end{equation}
which places the isolated four-site \(N_e = 2, 4\) crossing on the positive-hopping checkerboard orientation (\(p_x = +1\)) exactly at the particle--hole-centered chemical potential \(\mu_* = 1 = U/2\) when \(U = 2\) (with the particle--hole-conjugate \(N_e = 6, 4\) crossing on the opposite orientation \(p_x = -1\)). The cell-averaged pair operator is \(\overline{D}^+_x = \frac{1}{64}\sum_{\alpha=1}^{64} D^+_{x,\alpha}\).

\paragraph{Two-molecule staggered crystal.}
Each unit cell \(x \in (\Z/L\Z)^s\) (\(s \in \{2, 3\}\)) holds two seven-site molecules of opposite orientations \(\varepsilon \in \{+1, -1\}\) (14 sites per cell). With \((U, D, \mu, t, \alpha)\) inside the \(10^{-12}\)-box around \((2, 0.517, 0, 1, 0)\), the intracell Hamiltonian of molecule \((x, \varepsilon)\) is
\begin{equation}\label{eq:dimer-core}
\begin{aligned}
  h_{x,\varepsilon}
  &= \sum_{u=1}^{7} W_{(x,\varepsilon),u}(U)
  + p_x \sum_{X \in \{A,B\}} \sum_{j=0}^{1} \bigl(T_{X_j a_X} + t T_{X_j c}\bigr) \\
  &\quad + \varepsilon p_x \Bigl(D (T_{A_0 A_1} - T_{B_0 B_1}) + \mu (N_A - N_B) + \alpha (N_{a_A} - N_{a_B})\Bigr),
\end{aligned}
\end{equation}
where \(N_X = N_{X_0} + N_{X_1}\) and \(N_u = n_{u\uparrow} + n_{u\downarrow}\). Inter-molecule hopping uses the strictly positive \(7 \times 7\) channel matrix
\begin{equation}\label{eq:c-xi}
  C_\xi = (1 - \xi) P_{\mathrm{odd}} + \xi I_7,
  \qquad
  0 < \xi \le 10^{-60},
\end{equation}
whose small complementary term \(\xi I_7\), together with the intercell off-diagonal asymmetry \(\zeta > 0\) below, supplies strictly positive rates across all reflected channels for full boundary-accessible algebra generation and ground-state uniqueness. The intracell link between \((x, +1)\) and \((x, -1)\) carries amplitude \(g r p_x\) with \(r > 0\) satisfying \(0.62 \le r^2 / (2s) \le 0.625\), while across every intercell bond \((x, x + e_a)\) all four orientation pairs \((\varepsilon, \varepsilon')\) are coupled with amplitude \(g s_a(x)\) when \(\varepsilon = \varepsilon'\) and \(g s_a(x)(1 - \zeta)\) when \(\varepsilon \neq \varepsilon'\), where \(0 < \zeta \le 10^{-60}\). The pair observables are \(D^+_{x,\varepsilon}\) (on the four corners \(A_0, B_0, A_1, B_1\) in cyclic order) and the cell average \(\overline{D}^+_x = \frac{1}{2}(D^+_{x,+1} + D^+_{x,-1})\).

In either crystal, the \emph{full electronic two-particle density matrix} \(\Gamma^{(2)}\) in a state \(\omega\) is indexed by the set \(\mathcal{P}_2\) of all ordered pairs \((p_1, p_2)\) of distinct spin orbitals ordered first by their local cell-orbital slot and breaking ties by the global spin-orbital order \(o\) (so each unordered pair \(\{i, j\} \subset \iota\) appears once; choosing another pair-orientation convention conjugates \(\Gamma^{(2)}\) by a signed permutation matrix and transforms eigenmode coefficients consistently), with matrix elements
\begin{equation}\label{eq:2rdm}
  \Gamma^{(2)}_{p,q} = \omega\bigl((c^\dagger_{p_1} c^\dagger_{p_2})(c^\dagger_{q_1} c^\dagger_{q_2})^{\mathsf T}\bigr),
  \qquad p, q \in \mathcal{P}_2.
\end{equation}
Note that \(\Gamma^{(2)}\) spans the entire two-electron Hilbert space of the crystal, including every intra- and intercell, spin-singlet, and spin-triplet pair channel. Graph bipartiteness plays a decisive role for this observable: for the half-filled repulsive Hubbard model with unit hopping on connected bipartite graphs of uniformly bounded degree, Fauseweh~\cite{fauseweh2026} proves that the largest ground-state 2-RDM eigenvalue is subextensive in the number of sites. At the parameters of our half-filled condensation theorems, both staggered crystals carry modulated couplings and are nonbipartite because their nonzero diagonal hoppings close triangles (with two perimeter bonds in each square and with the two bonds to \(a_X\) in each molecule), whereas the bipartite planar array of Theorem~\ref{thm:square-bkt}(2) sits at filling \(3/4\) and concerns positive-temperature algebraic order.

\subsection{Symmetry laws and equilibrium twist response}\label{subsec:models-basic}

The following foundational result collects the exact algebraic, symmetry, twist-differentiability, and planar pair-matrix subextensivity properties established across all models above.

\begin{proposition}[Internal \(d_{x^2-y^2}\) symmetry and equilibrium response]\label{prop:foundations}
The following statements hold unconditionally on the finite electronic occupation Fock space:
\begin{enumerate}
  \item \emph{Fermionic algebra and internal \(B_1\) symmetry.} For every injective spin-orbital assignment, the creation matrices~\eqref{eq:create} satisfy the canonical anticommutation relations \(\{c_i^\dagger, c_j^\dagger\} = 0\) and \(\{c_i, c_j^\dagger\} = \delta_{ij}\). The pair operator \(D^+(u)\) in~\eqref{eq:dwave-op} raises electron number by \(2\), commutes with both total spin ladder operators \(S^\pm\), and satisfies \(D^+(u \circ \tau_g) = \chi_{B_1}(g) D^+(u)\) for \(g \in \{\mathrm{rot}, \mathrm{ref}\}\). Moreover, for arbitrary parameters in both subdivided planar arrays (Section~\ref{subsec:models-planar}) and in both staggered crystals (Section~\ref{subsec:models-crystals}), each generator \(g \in \{\mathrm{rot}, \mathrm{ref}\}\) lifts on every finite torus to an injective transpose-preserving \(\R\)-algebra automorphism \(\Phi_g\) of the full Fock operator algebra permuting on-site creation operators within cells (acting by \(\tau_g\) on the four corners, and simultaneously exchanging the two orientations and \(a_A \leftrightarrow a_B\) in the seven-site molecular models), leaving the electronic Hamiltonian strictly invariant (\(\Phi_g(H) = H\)), and satisfying the covariance law
  \begin{equation}\label{eq:b1-cov}
    \Phi_g(D^+_{x,\alpha}) = \chi_{B_1}(g)\, D^+_{x, u_g(\alpha)},
  \end{equation}
  where \(u_g = \mathrm{id}\) for square copies and \(u_g(\varepsilon, i) = (-\varepsilon, i)\) exchanges orientations for molecular copies. In particular, every individual square pair operator \(D^+_{x,\alpha}\) and every node- or cell-averaged pair operator \(\overline{D}^+_x\) is an exact eigenoperator of \(\Phi_g\) with eigenvalue \(\chi_{B_1}(g) \in \{-1, +1\}\).
  \item \emph{Equilibrium twist response.} For every periodic planar cell~\eqref{eq:general-H}, every torus size \(L = n + 4\), every valid particle-number selector \(k\), every \(\beta > 0\), and each coordinate axis \(a \in \{1, 2\}\), the Peierls-twisted partition function satisfies \(Z_{L,k,\beta}^{(a)}(0) = Z_k(H_L, \beta)\), is strictly positive real for all \(\theta \in \R\) (\(\operatorname{Im} Z_{L,k,\beta}^{(a)}(\theta) = 0\) and \(\operatorname{Re} Z_{L,k,\beta}^{(a)}(\theta) > 0\)), yields a differentiable free energy \(F_{L,k,\beta}^{(a)}(\theta)\) at every \(\theta \in \R\), and possesses a genuine second derivative \(\Upsilon_{L,k,\beta}^{(a)}\) at \(\theta = 0\).
  \item \emph{Subextensivity of the normalized planar pair matrix at fixed positive temperature.} For every fixed periodic planar cell~\eqref{eq:general-H}, any copy family \(\{v_\alpha\}_{\alpha \in \mathcal{C}_m}\), any eventually valid sequence of particle-number selectors \(k_L\), and every fixed \(\beta > 0\), the normalized planar \(d\)-wave pair correlation matrix \(\mathcal{M}_L\) in~\eqref{eq:pair-matrix} has a largest eigenvalue \(r_L\) satisfying \(\lim_{L \to \infty} r_L / L^2 = 0\).
\end{enumerate}
\end{proposition}

\begin{remark}[Internal versus lattice point-group symmetry]\label{rem:internal-b1}
Because the subdivided arrays and staggered crystals carry multi-site unit cells, the automorphism \(\Phi_g\) in Proposition~\ref{prop:foundations}(1) acts simultaneously on the internal corners of every cell rather than rotating the macroscopic Bravais lattice around a single origin. The resulting \(B_1\) character is therefore an exact \emph{internal} \(d_{x^2-y^2}\) pairing symmetry on the microscopic Fock space.
\end{remark}

%% file: planar_bkt.tex
\section{Fixed-temperature Berezinskii--Kosterlitz--Thouless order in two dimensions}\label{sec:planar-bkt}

We now state and explain the fixed-positive-temperature phase theorems for the two-dimensional subdivided four-site square and seven-site molecular arrays of Section~\ref{subsec:models-planar}. Throughout this section, every structural parameter \((C, N, M)\) and the weak hopping \(g > 0\) are fixed finite \emph{before} taking the thermodynamic limit \(L = n + 4 \to \infty\); no coupling is scaled with \(L\).

\subsection{Discrete-Gaussian twist potential and algebraic order}\label{subsec:planar-defs}

For any positive stiffness width \(K > 0\) and inverse temperature \(\beta > 0\), define the algebraic correlation exponent \(\eta(K) = 1/(2\pi K)\), the discrete-Gaussian winding weights \(w_K(j) = \ee^{-j^2/(2K)}\) (\(j \in \Z\)), the winding variance, and the \(2\pi\)-periodic twist free-energy potential
\begin{equation}\label{eq:spinwave-defs}
  \sigma^2(K) = \frac{\sum_{j \in \Z} j^2 \ee^{-j^2/(2K)}}{\sum_{j \in \Z} \ee^{-j^2/(2K)}},
  \qquad
  \Phi_{\beta, K}(\theta)
  = -\frac{1}{\beta}\log\frac{\sum_{j \in \Z} \cos(j\theta)\,\ee^{-j^2/(2K)}}{\sum_{j \in \Z} \ee^{-j^2/(2K)}}.
\end{equation}
The connection between equilibrium twist curvature and winding-number fluctuations has a path-integral precedent for Bose systems~\cite{pc1987}, and the distinction in two dimensions between the stiffness parameter \(K\) and the equilibrium winding variance \(\sigma^2(K)\) is discussed in~\cite{ps2000}.
On the \(L \times L\) torus \(\Lambda_L\), let \(R_{0,L}(x, y)\) denote the discrete lattice effective resistance between \(x, y \in \Lambda_L\), defined by \(R_{0,L}(x, y) = f(x) - f(y)\) where \(f : \Lambda_L \to \R\) solves the unit-dipole discrete Poisson equation
\begin{equation}\label{eq:network-res}
  \sum_{a=1}^{2}\bigl(2 f(z) - f(z + e_a) - f(z - e_a)\bigr)
  = \delta_{z,x} - \delta_{z,y}
  \qquad (z \in \Lambda_L).
\end{equation}
Define the two-dimensional square-lattice Green-function constant
\begin{equation}\label{eq:lat-const}
  \gamma_{\mathrm{lat}}
  = \sup_{r \in \Nat}\Biggl(\sum_{k=0}^{r-1}\frac{2}{2k+1} - \log(1 + r)\Biggr) - \frac{\log 2}{2}
  = \gamma_{\mathrm{E}} + \frac{3}{2}\log 2,
\end{equation}
where \(\gamma_{\mathrm{E}}\) is the Euler--Mascheroni constant, and the displaced torus theta sum
\begin{equation}\label{eq:displaced}
  \Theta_L(K; x, y)
  = \sum_{w \in \Z^2} \exp\!\Biggl(-\frac{1}{2K}\sum_{a=1}^{2}\Bigl(w_a + \frac{y_a - x_a}{L}\Bigr)^2\Biggr),
\end{equation}
with coordinates \(x_a, y_a \in \{0, \dots, L - 1\}\) denoting the canonical representatives of \(x, y \in \Lambda_L\). Given a real sequence \(q_L\) (eventually positive, extracted as the ratio \(c_L(2, 0) / c_L(0, 0)\) of real Fourier coefficients in the complex-angle electronic seam trace \(Z_{L,k_L,\beta}(-2\ii z_1, -2\ii z_2) = \sum_{j \in \Z^2} c_L(j)\,\ee^{z \cdot j}\) with \(c_L(0, 0) > 0\)), define the finite-torus correction factor
\begin{equation}\label{eq:torus-corr}
  \mathcal{C}_L(K, q_L; x, y)
  = \frac{\exp\!\bigl(-(\log q_L)\,R_{0,L}(x, y)\bigr)\,\bigl(\sum_{j \in \Z} \ee^{-j^2/(2K)}\bigr)^2}{\Theta_L(K; x, y)\,\exp(\gamma_{\mathrm{lat}}\,\eta(K))}.
\end{equation}

Write \(\mathcal{A}_m = \{\mathrm{avg}\} \cup (\mathcal{C}_m \times \mathcal{C}_m)\) for the index set of pair observables at a pair of coarse nodes \(x, y \in \Lambda_L\), with \(G_{L,a}(x, y) = \overline{G}_{L,k_L,\beta}(x, y)\) for \(a = \mathrm{avg}\) and \(G_{L,a}(x, y) = G_{L,k_L,\beta}^{(\alpha,\alpha')}(x, y)\) for \(a = (\alpha, \alpha')\). For fixed \(g, C, A_0 > 0\) and \(b_{\mathrm{h}} \in (0, 1)\), we say a planar model with sector sequence \(\{k_L\}\) satisfies the \emph{two-phase BKT property} with parameters \((g, C, A_0, b_{\mathrm{h}})\) if, for every fixed \(\beta > 0\):

\begin{itemize}
  \item \emph{Low-temperature BKT regime (\(1 \le \beta g^2 \le 2\)).} There exists a limiting stiffness width \(K \in [C, 4000C]\) and a running width sequence \(K_L \to K\) (with \(C \le K_L \le 4000C\) eventually) such that:
  \begin{enumerate}
    \item[(i)] \emph{Uniform finite-box algebraic and stiffness bounds:} eventually in \(L\), the sector \(k_L\) is valid, both coordinate stiffnesses satisfy \(C g^2 \le \Upsilon_{L,k_L,\beta}^{(a)} \le 113 C g^2\) with \(\liminf_{L\to\infty}\Upsilon_{L,k_L,\beta}^{(a)} \ge C g^2\), and for all distinct \(x \neq y \in \Lambda_L\) and all \(a \in \mathcal{A}_m\),
    \begin{equation}\label{eq:coarse-and-sharp}
      A_0\bigl(1 + R_L(x - y)\bigr)^{-1344000/C}
      \le G_{L,a}(x, y)
      \le \frac{1}{3}\bigl(1 + R_L(x - y)\bigr)^{-1/(64000 C)},
    \end{equation}
    as well as the sharp running-exponent bounds
    \begin{equation}\label{eq:sharp-power}
      \frac{1}{512}\bigl(1 + R_L(x - y)\bigr)^{-\eta(K_L)}
      \le G_{L,a}(x, y)
      \le \frac{1}{3}\bigl(1 + R_L(x - y)\bigr)^{-\eta(K_L)}.
    \end{equation}
    \item[(ii)] \emph{Common axial stiffness and logarithmic slope:} along both axes \(a \in \{1, 2\}\),
    \begin{equation}\label{eq:stiff-limit}
      \lim_{L \to \infty}\bigl(\beta\Upsilon_{L,k_L,\beta}^{(a)} - \sigma^2(K_L)\bigr) = 0,
      \qquad
      \lim_{L \to \infty} \Upsilon_{L,k_L,\beta}^{(a)} = \frac{\sigma^2(K)}{\beta} > 0,
    \end{equation}
    and for every sequence of pairs \(x_L, y_L \in \Lambda_L\) with \(R_L(x_L - y_L) \to \infty\) and every label choice \(a_L \in \mathcal{A}_m\),
    \begin{equation}\label{eq:log-slope}
      \lim_{L \to \infty}\Biggl(\frac{-\log G_{L,a_L}(x_L, y_L)}{\log\bigl(1 + R_L(x_L - y_L)\bigr)} - \eta(K_L)\Biggr) = 0,
      \qquad
      \lim_{L \to \infty} \frac{-\log G_{L,a_L}(x_L, y_L)}{\log\bigl(1 + R_L(x_L - y_L)\bigr)} = \eta(K).
    \end{equation}
    \item[(iii)] \emph{Thermodynamic and finite-torus correlation profiles:} for every fixed distinct \(x \neq y \in \Z^2\) and every \(a \in \mathcal{A}_m\), the full sequence \(G_{L,a}(x \bmod L, y \bmod L)\) converges to a limiting kernel \(W_a(x, y)\) (and every subsequential limit satisfies~\eqref{eq:sharp-power} with \(K\) and~\eqref{eq:log-slope} on \(\Z^2\)). Moreover, there exists a single positive amplitude
    \begin{equation}\label{eq:amp-bounds}
      \frac{2^{-\eta(K)}}{512} \le A \le \frac{2^{\eta(K)}}{3},
    \end{equation}
    common to all \(a \in \mathcal{A}_m\) (not claimed to be a universal function of \(K\) alone), such that along every sequence \(x_n, y_n \in \Z^2\) with \(\norm{x_n - y_n}_\infty \to \infty\),
    \begin{equation}\label{eq:iso-asym}
      \norm{x_n - y_n}_2^{\eta(K)}\,W_a(x_n, y_n) \longrightarrow A
      \qquad \text{uniformly in } a \in \mathcal{A}_m.
    \end{equation}
    Furthermore, eventually in \(L\), the complex-angle electronic seam trace admits a real Fourier expansion \(Z_{L,k_L,\beta}(-2\ii z_1, -2\ii z_2) = \sum_{j \in \Z^2} c_L(j)\,\ee^{z \cdot j}\) with \(c_L(0, 0) > 0\) whose ratio \(q_L = c_L(2, 0)/c_L(0, 0)\) converges to \(\ee^{-1/(2K)} > 0\) (hence is eventually positive, without asserting coefficientwise positivity of all \(c_L(j)\)), and with the lattice effective resistance \(R_{0,L}\) of~\eqref{eq:network-res}, along every sequence \(x_L, y_L \in \Lambda_L\) with \(R_L(x_L - y_L) \to \infty\) (up to the torus diameter),
    \begin{equation}\label{eq:torus-profile}
      \mathcal{C}_L(K, q_L; x_L, y_L)\,G_{L,a}(x_L, y_L) \longrightarrow A
      \qquad \text{uniformly in } a \in \mathcal{A}_m.
    \end{equation}
    \item[(iv)] \emph{Joint two-axis twist free-energy difference and \(2\pi\)-periodicity:} the single-axis shift \(F_{L,k_L,\beta}^{(a)}(\theta) - F_{L,k_L,\beta}^{(a)}(0)\) converges uniformly on \(\R\) to \(\Phi_{\beta, K}(\theta)\); the joint two-axis free-energy difference \(F_{L,k_L,\beta}(\theta_1, \theta_2) - F_{L,k_L,\beta}(0, 0)\) converges uniformly on \(\R^2\) to \(\Phi_{\beta, K}(\theta_1) + \Phi_{\beta, K}(\theta_2)\); more generally, defining the centered directional slices \(A_{L,p,v}(t) = F_{L,k_L,\beta}(p + t v) - F_{L,k_L,\beta}(0, 0)\) and \(a_{p,v}(t) = \Phi_{\beta, K}(p_1 + t v_1) + \Phi_{\beta, K}(p_2 + t v_2)\) for \(p = (p_1, p_2) \in \R^2\) and \(v = (v_1, v_2) \in \R^2\), for every integer order \(r \ge 0\) and every direction \(v \in \R^2\), the \(r\)-th derivative \(A_{L,p,v}^{(r)}\) is eventually differentiable in \(t \in \R\) at every base point \(p \in \R^2\) (and likewise \(a_{p,v}^{(r)}\) is differentiable in \(t\)) with \(\sup_{p \in \R^2}\bigl\lvert A_{L,p,v}^{(r)}(0) - a_{p,v}^{(r)}(0)\bigr\rvert \to 0\); and \(\Phi_{\beta, K}\) satisfies \(\Phi_{\beta, K}(0) = 0\), \(\Phi_{\beta, K}''(0) = \sigma^2(K)/\beta\), fundamental period \(2\pi\), and \(\Phi_{\beta, K}(\theta) > 0\) for all \(\theta \in (0, 2\pi)\).
    \item[(v)] \emph{Pair-matrix eigenvalue scaling:} the largest eigenvalue \(r_L\) of \(\mathcal{M}_L\) in~\eqref{eq:pair-matrix} satisfies \(L^{2-\eta(K_L)} / 1024 \le r_L \le 8 L^{2-\eta(K_L)}\) eventually, with \(r_L \to \infty\), \(r_L / L^2 \to 0\), and \(\log r_L / \log L \to 2 - \eta(K)\) (so \(r_L = L^{2-\eta(K)+o(1)}\)).
  \end{enumerate}
  \item \emph{High-temperature normal regime (\(0 < \beta g^2 \le b_{\mathrm{h}}\)).} For the exact same Hamiltonian and sector sequence: eventually in \(L\), \(\abs{G_{L,a}(x, y)} \le 96 \cdot 2^{-R_L(y - x)}\) for all \(x, y \in \Lambda_L\) and all \(a \in \mathcal{A}_m\); both axial stiffnesses vanish (\(\Upsilon_{L,k_L,\beta}^{(a)} \to 0\)); the two-axis twist response is exponentially flat,
  \begin{equation}\label{eq:wake-flat}
    \bigl\lvert F_{L,k_L,\beta}(\theta_1, \theta_2) - F_{L,k_L,\beta}(0, 0)\bigr\rvert
    + \bigl\lvert \Upsilon_{L,k_L,\beta}^{(a)}\bigr\rvert
    \le \Bigl(\frac{3}{4}\Bigr)^L
    \qquad (\forall \theta_1, \theta_2 \in \R,\; a \in \{1, 2\});
  \end{equation}
  and the largest eigenvalue of \(\mathcal{M}_L\) stays bounded (\(\abs{r_L} \le 3072\) eventually).
\end{itemize}

\subsection{Canonical and grand-canonical phase theorems}\label{subsec:planar-theorems}

For the four-site square array, write the electron density of a canonical particle-number sequence \(\{j_L\}\) as \(\rho_L = j_L / \bigl(4M(2N - 1)L^2\bigr)\). Define the crossing equations for \(X \in [3, 6]\) and \(Y \in [2, 4]\) by
\begin{equation}\label{eq:crossing-cubics}
  (X - 2d)\bigl(X(X + U) - 4d^2\bigr) - 8(2X + U + 4d) = 0,
  \qquad
  \bigl((Y + U)Y - 12\bigr)(Y + 2U) - 4Y = 0.
\end{equation}

\begin{theorem}[Two-phase BKT structure for four-site square arrays]\label{thm:square-bkt}
For all sufficiently large integers \(C\), then all sufficiently large multiples \(N = 4(a + 1)\) of \(4\), then all sufficiently large even \(M = 2(m + 1)\) (satisfying \(M/2 > NC/2 + 1\)), there exist \(g_0 > 0\) and \(b_{\mathrm{h}} \in (0, 1)\) (fixed finite independently of \(L\); taking common minima across the three parts below) such that:
\begin{enumerate}
  \item \emph{Arbitrary canonical density sequences.} For all \(U \in [3/2, 3]\), \(d \in [-1/10, 13/20]\), \(0 < g \le g_0\), and \(\lambda \in [9/10, 11/10]\), setting \(\mu = 0\), for every limiting density \(\rho \in [0.56, 0.94]\) and \emph{every} integer sequence \(j_L \in \Nat\) with \(\rho_L \to \rho\) (with no parity or convergence-rate restriction; thermal quantities evaluated on the eventually valid tail), the canonical ensemble \(k_L = j_L\) satisfies the two-phase BKT property with parameters \((g, C, 1/300, b_{\mathrm{h}})\).
  \item \emph{Connected simple bipartite graph at exact \(3/4\) filling.} For all \(U \in [3/2, 3]\) and \(0 < g \le g_0\), taking \(d = 0\), \(\lambda = 1\), \(\mu = 0\), and exact \(3/4\) filling \(j_L = 3M(2N - 1)L^2\) in every box, the weak hopping satisfies \(0 < t_w < 1\), the underlying hopping graph on every torus \(\Lambda_L\) is connected, simple, and bipartite with only the two equal-sign hopping amplitudes \(\{1, t_w\}\), and the canonical ensemble satisfies the two-phase BKT property with parameters \((g, C, 1/300, b_{\mathrm{h}})\).
  \item \emph{Grand-canonical window.} For each \(U \in [3/2, 3]\) and \(d \in [-1/10, 13/20]\), there exist \(X \in [3, 6]\) and \(Y \in [2, 4]\) solving~\eqref{eq:crossing-cubics} such that for every \(0 < g \le g_0\), \(\lambda \in [9/10, 11/10]\), and detuning \(\abs{\delta} \le 12\), setting \(\mu = (X - Y)/2 + \delta g^2\), the grand-canonical ensemble (\(k_L = \varnothing\)) satisfies the two-phase BKT property with parameters \((g, C, 1/300, b_{\mathrm{h}})\).
\end{enumerate}
\end{theorem}

For the seven-site molecular array, denote the canonical electron density by \(\rho_L^{(7)} = j_L / \bigl(7M(2N - 1)L^2\bigr)\).

\begin{theorem}[Seven-site molecular arrays: grand-canonical and canonical phases]\label{thm:molecular-bkt}
For all sufficiently large real \(C > 0\), then all sufficiently large integers \(N = r + 1\), then all sufficiently large even \(M = 2(m + 1)\), there exist \(g_0 > 0\) and \(b_{\mathrm{h}} \in (0, 1)\) (fixed finite independently of \(L\)) such that whenever \((U, d, \mu, t, \alpha)\) lies within \(\ell^\infty\) distance \(10^{-12}\) of \((2, 0.517, 0, 1, 0)\) and \(0 < g \le g_0\):
\begin{enumerate}
  \item \emph{Grand-canonical window.} For every chemical-potential shift \(\abs{\nu} \le 11\), the grand-canonical ensemble (\(k_L = \varnothing\)) satisfies the two-phase BKT property with parameters \((g, C, 1/520, b_{\mathrm{h}})\).
  \item \emph{Arbitrary canonical density sequences.} Setting \(\nu = 0\), for every limiting density \(\rho \in [0.90, 1.10]\) and every integer sequence \(j_L \in \Nat\) with \(\rho_L^{(7)} \to \rho\) (evaluated on the eventually valid tail), the canonical ensemble \(k_L = j_L\) satisfies the two-phase BKT property with parameters \((g, C, 1/520, b_{\mathrm{h}})\).
\end{enumerate}
\end{theorem}

\subsection{Equation of state and canonical--grand-canonical equivalence}\label{subsec:planar-equiv}

In both planar arrays, at fixed structural parameters, couplings, and temperature, the limiting density, stiffness width \(K\), and Euclidean asymptotic amplitude \(A\) vary continuously with the chemical-potential field (and hence with density), and matched canonical and grand-canonical ensembles agree identically on both \(K\) and the off-diagonal thermodynamic pair kernel.

\begin{theorem}[Equation of state and ensemble equivalence]\label{thm:equivalence}
Let \(S = [-0.4, 0.4]\), let \(n_{\mathrm{gc}}(L)\) denote the grand-canonical mean electron density per site on \(\Lambda_L\), and refer to the sharp running-exponent bounds~\eqref{eq:sharp-power} (together with \(K_L \to K \in [C, 4000C]\)) and properties (ii), (iii), (iv), and (v) of Section~\ref{subsec:planar-defs} as the \emph{macroscopic BKT properties} at width \(K\) (excluding the separate coarse bounds~\eqref{eq:coarse-and-sharp} and finite-box stiffness band \(C g^2 \le \Upsilon_{L,k_L,\beta}^{(a)} \le 113 C g^2\), which hold as additional calibrated consequences).
\begin{enumerate}
  \item \emph{Four-site square arrays.} Under the same quantifier order on \((C, N, M)\) as in Theorem~\ref{thm:square-bkt}, there exists \(g_0 > 0\) such that for every \(U \in [3/2, 3]\) and \(d \in [-1/10, 13/20]\), there exist crossing roots \((X, Y)\) solving~\eqref{eq:crossing-cubics} and effective exchange constants \(38 < J < 364\), \(Z > 31\), \(J - Z > 11/100\), and \(\abs{h} \le 3\) with the following property. For every fixed \(0 < g \le g_0\), \(\lambda \in [9/10, 11/10]\), and \(\beta > 0\) with \(1 \le \beta g^2 \le 2\), consider the one-parameter chemical-potential family \(\mu(\gamma) = (X - Y)/2 + \half(h + \gamma(J + Z))g^2\). There exist functions \(\rho, K : \R \to \R\) (continuous on \(S\)), a continuous function \(A : S \to (0, \infty)\), and a mean-field amplitude \(w \in (0.49, 1/2)\) solving
  \begin{equation}\label{eq:mf-w}
    \frac{1}{2} - \frac{1}{1 + \ee^{\beta g^2 J w}} = w
  \end{equation}
  such that: (a) \(n_{\mathrm{gc}}(L) \to \rho(\gamma)\) for all \(\abs{\gamma} < 201/500\), \(\rho\) is strictly increasing and continuous on \(S\) with \(\abs{\rho(\gamma) - (3 + 2\gamma)/4} < 0.0012\), mapping \(S\) onto a set containing \([0.56, 0.94]\) with unique continuous inverse \(q : [0.56, 0.94] \to S\); (b) throughout \(\gamma \in S\), the grand-canonical ensemble at \(\mu(\gamma)\) satisfies all macroscopic BKT properties at width \(K(\gamma)\) (with the axial stiffnesses and every fixed off-diagonal pair correlation \(G_{L,a}(x, y)\) for \(x \neq y\) converging uniformly over \(\gamma \in S\), and \(\norm{x_n - y_n}_2^{\eta(K(\gamma))} W_{\gamma,a}(x_n, y_n) \to A(\gamma) > 0\) uniformly over \(\gamma \in S\) as \(\norm{x_n - y_n}_\infty \to \infty\)); (c) both \(K \circ q\) and \(A \circ q\) are continuous on \([0.56, 0.94]\) at these fixed couplings and \(\beta\); (d) setting \(K_0(\gamma) = \beta C g^2 \lambda^2 J (w^2 - \gamma^2) > 0\), one has \(\abs{K(\gamma) - K_0(\gamma)} \le K_0(\gamma)^{-1}\) on \(S\); and (e) for every \(\gamma \in S\) such that \(\rho(\gamma) \in [0.56, 0.94]\) and every sequence with \(\rho_L \to \rho(\gamma)\), the canonical ensemble at \(\mu = 0\) has the \emph{exact same} limiting width \(K(\gamma)\) (satisfying all macroscopic BKT properties) and agrees identically with the grand-canonical ensemble at \(\mu(\gamma)\) on the off-diagonal limiting pair kernel \(W_{\gamma,a}(x, y)\) for all distinct \(x \neq y \in \Z^2\) (combining with a common smaller \(g_0\) from Theorem~\ref{thm:square-bkt} adds the separate coarse bounds~\eqref{eq:coarse-and-sharp}, finite-box stiffness band, and high-temperature regime).
  \item \emph{Seven-site molecular arrays.} Under the same quantifier order on \((C, N, M)\) as in Theorem~\ref{thm:molecular-bkt}, there exists \(g_0 > 0\) such that for every fixed \((U, d, \mu, t, \alpha)\) within \(10^{-12}\) of \((2, 0.517, 0, 1, 0)\), there exist \(66.5 < J < 69.7\) and \(1.10 < v < 1.25\) with the following property. Keeping the internal molecular potential \(\mu\) fixed, for every \(0 < g \le g_0\) and \(\beta > 0\) with \(1 \le \beta g^2 \le 2\), consider the grand-canonical shift family \(\nu_{\mathrm{gc}}(\gamma) = \half J(1 + v)\gamma\) (which reaches \(\nu_{\mathrm{gc}}(0.4) > 27.93\), beyond the independent window \(\abs{\nu} \le 11\) of Theorem~\ref{thm:molecular-bkt}(1)). Then there exist functions \(\rho, K : \R \to \R\) (continuous on \(S\)), a continuous function \(A : S \to (0, \infty)\), and \(w \in (0.49, 1/2)\) solving~\eqref{eq:mf-w} such that (a)--(d) hold with target density interval \([0.90, 1.10]\), error bound \(\abs{\rho(\gamma) - (7 + 2\gamma)/7} < 0.0004\), and bare stiffness \(K_0(\gamma) = \beta C g^2 J (w^2 - \gamma^2)\) (including all macroscopic BKT properties across all \(\gamma \in S\)); and (e) for every \(\gamma \in S\) such that \(\rho(\gamma) \in [0.90, 1.10]\) and every sequence with \(\rho_L^{(7)} = j_L / \bigl(7M(2N - 1)L^2\bigr) \to \rho(\gamma)\), the canonical ensemble at \(\nu_{\mathrm{can}} = 0\) (with the same internal \(\mu\)) has the \emph{exact same} limiting width \(K(\gamma)\) (satisfying all macroscopic BKT properties) and off-diagonal limiting pair kernel \(W_{\gamma,a}(x, y)\) (\(x \neq y\)) as the grand-canonical ensemble at \(\nu_{\mathrm{gc}}(\gamma)\) (again combining with a common smaller \(g_0\) from Theorem~\ref{thm:molecular-bkt} for the separate coarse bounds~\eqref{eq:coarse-and-sharp}, finite-box stiffness band, and high-temperature regime).
\end{enumerate}
\end{theorem}

\subsection{Proof architecture for the planar arrays}\label{subsec:planar-proof}

The proofs of Theorems~\ref{thm:square-bkt}--\ref{thm:equivalence} proceed directly from the finite electronic Fock matrices through six controlled stages without truncating excited states or assuming effective spin models.

\paragraph{Stage 1: Certified local spectroscopy and second-order pair exchange.}
On an isolated four-site square (\(2^8 = 256\) Fock states) at \(U \in [3/2, 3]\) and \(d \in [-1/10, 13/20]\), restricting to three-dimensional symmetry subspaces isolates the positive spectral parameters \(X \in [3, 6]\) and \(Y \in [2, 4]\) solving~\eqref{eq:crossing-cubics}, corresponding to the bare crossing ground energies \(-X\) (\(N_e = 2\) singlet) and \(-Y\) (\(N_e = 4\) singlet). Applying the uniform on-site potential \(-\mu_* N_e\) with \(\mu_* = (X - Y)/2\) aligns both states at the common energy \(Y - 2X\), and shifting by \(-(Y - 2X)I\) places the crossing doublet at zero. Exact rational block-decomposition certificates prove across all \(256\) occupation states that the shifted local Hamiltonian vanishes solely on the two-dimensional singlet doublet \(\operatorname{span}\{\ket{s}, \ket{b}\}\), with uniform spectral gap \(\Delta_{\mathrm{sq}} \ge 11/1000\) to all remaining \(254\) excited states and pair-creation matrix element \(\bra{b} D^+ \ket{s} > 8/25\). For two coupled squares connected at matching corners, exact reduced-resolvent identities prove that the second-order effective Hamiltonian on the four-dimensional doublet tensor space has exact easy-plane pseudospin-\(1/2\) form
\begin{equation}\label{eq:spin-link}
  K_{\mathrm{eff}} = c_0 + Z S^z_1 S^z_2 + h(S^z_1 + S^z_2) - \frac{J}{2}(S^+_1 S^-_2 + S^-_1 S^+_2),
\end{equation}
with \(J > 38\), \(Z > 31\), and strictly positive easy-plane anisotropy \(J - Z > 11/100\) across the entire \((U, d)\) rectangle. For the seven-site molecule (\(2^{14} = 16,384\) Fock states), exact rational matrix certificates covering all \(20\) representative spin-occupation sectors (with witness rows stored across twelve data tables) prove across all particle sectors that within \(10^{-12}\) of \((2, 0.517, 0, 1, 0)\), at the particle--hole-centered uniform potential (before the external detuning \(-\nu g^2 N_e\)), the isolated doublet sits at \(N_e = 6, 8\) with energy \(E = -12.4886614361146 \pm 2 \cdot 10^{-10}\), spectral gap \(\Delta_{\mathrm{mol}} \ge 0.0116\), pair overlap \(\bra{v} D^+ \ket{s} \in (0.24161, 0.24164)\), and two orientation-dependent second-order exchange branches
\begin{equation}\label{eq:mol-exchange}
  J_\pm = J(1 \pm j),
  \qquad
  Z_\pm = J(v \pm w_{\mathrm{ex}}),
\end{equation}
with \(66.5 < J < 69.7\), \(0.004 < j < 0.051\), \(1.10 < v < 1.25\), and \(0.01 < w_{\mathrm{ex}} < 0.11\) (where \(+\) denotes opposite-orientation pairs and \(-\) denotes same-orientation pairs). In sharp contrast to the bipartite four-site square link, individual molecular links satisfy \(Z_\pm > J_\pm\) and are \emph{not} easy-plane; instead, because the molecular vertex couples every unordered pair of copies across both orientations (rather than splitting copies bipartite by orientation), completing the collective vertex quadratic form produces a ferromagnetic symmetric planar exchange of strength \(J\) alongside strictly positive penalties proportional to \(1 + v\), \(1 - w_{\mathrm{ex}}\), and \(1 + j\) on total longitudinal, orientation-staggered longitudinal, and orientation-staggered transverse imbalances, driving the radial saddle~\eqref{eq:mf-w} and bare stiffness \(K_0(\gamma) = \beta C g^2 J(w^2 - \gamma^2)\).

\paragraph{Stage 2: Vertex concentration and charge-\(2e\) periodicity.}
At each decorated vertex, the \(M = 2(m + 1)\) copies interact with strength \(g/\sqrt{m+1}\) (or \(g/\sqrt{M}\)), creating a finite-volume mean-field shell whose collective pseudospin length concentrates tightly around the radial saddle \(w \in (0.49, 1/2)\) of~\eqref{eq:mf-w} as \(M\) becomes large, while preserving full quantum dynamics on all \(2^8\) (or \(2^{14}\)) local states via imaginary-time path interpolation. Expanding the Peierls-twisted electronic trace in directed bond currents separates even-charge pair flows from odd single-electron currents. Using the certified local gap \(\Delta_{\mathrm{sq}}\) or \(\Delta_{\mathrm{mol}}\), odd-sector energy estimates control odd-sector occupation and large connected odd-current components, and a M\"obius cutoff exponentially suppresses large connected odd components and all odd winding sectors simultaneously across all real twist angles (while retaining short odd-current components), restoring charge-\(2e\) (\(2\pi\)) periodicity of the limiting twist free-energy difference.

\paragraph{Stage 3: Height duality and finite-range multiscale comparison.}
After summing over admissible closed, zero-winding residual currents \(j_{\mathrm{odd}}\) supported on the retained short odd components, the electronic current splits as \(J_{\mathrm{el}} = 2 u + j_{\mathrm{odd}}\), where a pair insertion satisfies \(\operatorname{div} J_{\mathrm{el}} = 2(\delta_x - \delta_y)\), \(\operatorname{div} u = \delta_x - \delta_y\), and \(\operatorname{wind} J_{\mathrm{el}} = 2 \operatorname{wind} u\). At fixed pair winding \(m \in \Z^2\), the reduced pair current \(u\) is parametrized by a fixed reference current carrying both the source--sink pair and the prescribed winding plus a rotated pinned integer height field, \(u = J_{\mathrm{ref}}(x, y, m) + \nabla^\perp h\). Rather than inverting global lattice covariances, the proof applies a dyadic finite-range decomposition directly to finite exponential sums, tracks a single running width \(K_L \in [C, 4000C]\), and bounds the nonlinear linked-cluster remainders in an analytic dual test norm. Comparing finite-box partition ratios with and without two-point pair insertions yields~\eqref{eq:sharp-power}, uniform convergence of the centered two-axis twist free-energy difference and all of its directional derivatives to \(\Phi_{\beta, K}(\theta_1) + \Phi_{\beta, K}(\theta_2)\), and the pair-matrix eigenvalue bounds \(L^{2-\eta(K_L)} / 1024 \le r_L \le 8 L^{2-\eta(K_L)}\). Related finite-range renormalization-group analyses~\cite{bgm2004} have treated the two-dimensional Coulomb gas along a segment of the Kosterlitz--Thouless transition line~\cite{falco2012}, the high-temperature flow and scaling limit of the two-dimensional discrete Gaussian model~\cite{bpr2024,bprII2024}, asymptotics for generating functions of microscopic height differences~\cite{park2025}, and, as a particularly close analogue to our pair insertion, a dual line defect yielding sharp low-temperature spin correlations in the planar Villain model~\cite{pw2026}.

\paragraph{Stage 4: Four-probe determinant isotropy and torus diameter profile.}
To pass from two-sided bounds~\eqref{eq:sharp-power} to a single direction-independent positive asymptotic amplitude \(A\) in~\eqref{eq:iso-asym} and~\eqref{eq:torus-profile}, the proof evaluates \(2 \times 2\) determinants of correlation ratios across general probe arrays \(X_i, Y_j\) and applies rank-one factorization together with lattice symmetry (without requiring a common pole) to cancel short-distance local factors cleanly against the long-distance propagator. In the mesoscopic regime \(16 \le r\) and \(2r \le L\) (\(r = \norm{x - y}_\infty\)), the discrete square-lattice resistance satisfies the explicit asymptotic
\begin{equation}\label{eq:res-asym}
  \bigl\lvert \pi R_{0,L}(x, y) - \log\norm{x - y}_2 - \gamma_{\mathrm{lat}} \bigr\rvert
  \le \frac{4096}{r} + \frac{8192 r}{L},
\end{equation}
which yields the Euclidean limit~\eqref{eq:iso-asym} on \(\Z^2\). Up to the torus diameter, where the remainder in~\eqref{eq:res-asym} need not vanish, the diameter-scale profile~\eqref{eq:torus-profile} retains the exact finite-torus resistance \(R_{0,L}\), displaced theta sum \(\Theta_L(K; x, y)\), and electronic winding ratio \(q_L \to \ee^{-1/(2K)}\), collapsing all directions and internal copy pairs onto the same constant \(A\).

\paragraph{Stage 5: Contour canonical projection and ensemble equivalence.}
At a moving finite-volume minimizing field \(s_L\) satisfying \(s_L \to q(\rho)\) (with chemical shift \(a_L = \mu(s_L)\) for squares, and uniform shift \(a_L = \nu_{\mathrm{gc}}(s_L) g^2\) keeping the internal molecular parameter \(\mu\) fixed for molecules), the unshifted canonical trace at electron count \(j_L\) is recovered by Fourier projection
\begin{equation}\label{eq:fourier-proj}
  Z^{(0)}_{L, j_L}
  = \frac{\ee^{-\beta a_L j_L}}{2\pi}\int_{-\pi}^{\pi} \ee^{-\ii j_L \phi}\, Z_{\mathrm{gc}, L}(a_L + \ii\phi/\beta)\,d\phi,
\end{equation}
where the prefactor \(\ee^{-\beta a_L j_L}\) cancels in normalized correlation and twist ratios. An off-axis characteristic-function tail estimate directly controls the outer Fourier tails, while analytic estimates control the central saddle arc around \(\phi = 0\); separately, a charge-variance lower bound derived from the characteristic-function estimate supplies strict convexity of the thermodynamic pressure (making the grand-canonical density \(\rho(\gamma)\) strictly increasing across \(S = [-0.4, 0.4]\)), while interior smoothness of the limiting pressure establishes continuity of \(\rho\). Thus each target density determines a unique limiting field \(q(\rho)\) (with no uniqueness assertion needed for the finite-volume minimizers \(s_L\)), accommodating arbitrary parity and convergence rates of \(\rho_L \to \rho\) and matching the canonical and grand-canonical stiffness width and off-diagonal limiting pair kernel identically.

\paragraph{Stage 6: High-temperature exponential decay.}
At sufficiently high scaled temperature \(0 < \beta g^2 \le b_{\mathrm{h}}\), finite-difference bounds on the complex-angle electronic trace control connected hopping clusters eventually uniformly over the admissible canonical particle-number band (together with the corresponding grand-canonical estimates, while an unrestricted valid-sector exponential decay bound holds under a stronger microscopic small-\(\beta\) budget condition), yielding \(\abs{G_{L,a}(x, y)} \le 96 \cdot 2^{-R_L(y-x)}\), the exponentially flat two-axis bound~\eqref{eq:wake-flat}, vanishing stiffness, and bounded pair-matrix eigenvalues.

%% file: crystals.tex
\section{Two-electron condensation and ground-state structure in periodic crystals}\label{sec:crystals}

We now turn to the two- and three-dimensional periodic staggered crystals of Section~\ref{subsec:models-crystals}, where reflection positivity gives explicit quantitative off-diagonal long-range order (ODLRO) in the full electronic two-particle density matrix~\eqref{eq:2rdm}, exact finite-box ground-state uniqueness and symmetry, and fixed-volume analyticity of the ground-state twist curvature. Throughout this section, \(L = 2(d_{\mathrm{lat}} + 1)\), \(V = L^s\), \(b = \beta g^2\), and all couplings are fixed independently of \(L\); all quantitative condensation, twist-response, and ground-state statements take \(d_{\mathrm{lat}} = 2m\) even (so \(L = 4m + 2 \equiv 2 \pmod 4\), with odd half-period \(L/2 = d_{\mathrm{lat}} + 1\)), except the half-filling identity in Theorem~\ref{thm:square-crystal}(1), which holds for \(d_{\mathrm{lat}} > 0\) of either parity and all real \(\beta \in \R\).

\subsection{Sixty-four-square staggered crystals}\label{subsec:crystals-square}

In the 64-square crystal (\(U = 2, \mu_{\mathrm{chem}} = 1\)), let \(\delta_*\) denote the unique real root in \([0.6173374, 0.6173375]\) of the cubic~\eqref{eq:crystal-cubic}, write \(G_L^{\mathrm{sq}}(x, y) = \langle \overline{D}^+_x \overline{D}^-_y \rangle_{\varnothing,\beta}\) for the untwisted cell-averaged pair correlation, and write \(\Upsilon_{L,\beta}^{(a,b)} = L^{2-s} \partial_\theta^2 F_{L,\beta}^{(a,b)}(0)\) for the normalized equilibrium helicity modulus across seam \(b \in \Z/L\Z\) normal to axis \(a \in \{1, \dots, s\}\).

\begin{theorem}[Condensation and twist response in sixty-four-square crystals]\label{thm:square-crystal}
The cubic~\eqref{eq:crystal-cubic} has a unique root \(\delta_* \in [0.6173374, 0.6173375]\). For the 64-square staggered crystal:
\begin{enumerate}
  \item \emph{Exact half-filling and strict finite-box twist response.} For every dimension \(1 \le s \le 3\), every \(d_{\mathrm{lat}} > 0\) (of either parity), and all \(g, \beta \in \R\), at \(\delta = \delta_*\) the untwisted grand-canonical mean electron number is identically half-filled: \(\langle \sum_u N_u \rangle = 4 \cdot 64 V\). Moreover, for every dimension \(s \ge 1\), every even \(d_{\mathrm{lat}} \ge 0\), any \(\delta \in \R\), any \(g > 0\), any \(\beta > 0\), and every axis \(a\) and seam \(b\), the twisted partition function \(Z_{L,\beta}^{(a,b)}(\theta)\) is strictly positive real for all \(\theta \in \R\), \(4\pi\)-periodic, satisfies \(F_{L,\beta}^{(a,b)}(0) < F_{L,\beta}^{(a,b)}(\theta)\) whenever \(\cos(\theta/2) \neq 1\), obeys the finite-difference bound \(2\bigl(Z(0) - Z(\theta)\bigr) \le \beta Z(0) F''(0) \theta^2\) for all \(\theta > 0\), and has strictly positive stiffness \(F_{L,\beta}^{(a,b)''}(0) > 0\).
  \item \emph{Three-dimensional ODLRO and fixed-temperature stiffness (\(s = 3\)).} At \(\delta = \delta_*\), for every \(0 < g \le 10^{-18}\) and every \(\beta > 0\) with \(\beta g^2 \ge 1/200\):
  \begin{itemize}
    \item[(a)] for all even \(d_{\mathrm{lat}} \ge 128\) (\(L \ge 258\)), \(G_L^{\mathrm{sq}}(x, y) \ge 0.00507\) for all distinct \(x \neq y\), and the full electronic two-particle density matrix \(\Gamma^{(2)}\) in~\eqref{eq:2rdm} has an eigenvalue
    \begin{equation}\label{eq:3d-sq-odlro}
      \lambda_{\mathrm{max}}(\Gamma^{(2)}) \ge 512 (V - 1) \cdot 0.00507;
    \end{equation}
    \item[(b)] for all \(L = 4m + 2 \ge 2 \cdot 10^8\) with \(1/200 \le \beta g^2 \le 0.001 V\), \(\Upsilon_{L,\beta}^{(a,b)} > 10^{-8} g^2\) for every axis \(a\) and seam \(b\); and
    \item[(c)] at any fixed \(\beta g^2 \ge 1/200\), for every axis \(a\) and any sequence of seams \(b_m\), the extended-real lower limit in \(\overline{\R}\) satisfies \(\liminf_{m \to \infty} \Upsilon_{4m+2,\beta}^{(a,b_m)} \ge 10^{-8} g^2\).
  \end{itemize}
  \item \emph{Two-dimensional logarithmic-cooling ODLRO and zero-temperature limit (\(s = 2\)).} At \(\delta = \delta_*\), for every \(0 < g \le 10^{-18}\):
  \begin{itemize}
    \item[(a)] for all even \(d_{\mathrm{lat}} > 0\) (\(L \ge 6\)) and \(\beta > 0\), \(G_L^{\mathrm{sq}}(x, y) \ge 0.01105\) for all distinct \(x \neq y\) whenever \(\beta g^2 \ge 1 + \log(k + 1)\) for some \(k \in \Nat\) with either \(k \ge L/2\) or a \(k\)-step nearest-neighbor path joining \(x\) and \(y\); and whenever \(\beta g^2 \ge 1 + \log(1 + L/2)\), \(\Gamma^{(2)}\) has an eigenvalue at least \(512(V - 1) \cdot 0.01105\);
    \item[(b)] taking the real-valued lower limit \(\beta \to \infty\) first in each box and then \(L \to \infty\), for every sequence of eventually distinct pairs \(x_m \neq y_m\),
    \begin{equation}\label{eq:2d-sq-t0}
      \liminf_{m \to \infty} \liminf_{\beta \to \infty} G_{4m+2,\beta}^{\mathrm{sq}}(x_m, y_m) > 0.011;
    \end{equation}
    \item[(c)] for all \(L = 4m + 2 \ge 10^4\) and \(\max\bigl(10^6,\, 1 + \log(1 + L/2)\bigr) \le \beta g^2 \le V\), \(\Upsilon_{L,\beta}^{(a,b)} > 10^{-8} g^2\) for every axis \(a\) and seam \(b\).
  \end{itemize}
\end{enumerate}
\end{theorem}

\subsection{Two-molecule staggered crystals and simultaneous limits}\label{subsec:crystals-dimer}

In the two-molecule crystal (\(s \in \{2, 3\}\)), let the internal parameters \((U, D, \mu, t, \alpha)\) lie within \(10^{-12}\) of \((2, 0.517, 0, 1, 0)\), with \(r > 0\) obeying \(0.62 \le r^2/(2s) \le 0.625\) and \(0 < \xi, \zeta \le 10^{-60}\). Define the dimension-dependent thermal floor
\begin{equation}\label{eq:dimer-floor}
  b_{\min}^{\mathrm{mol}}(s, d_{\mathrm{lat}})
  = \begin{cases}
      10^4\bigl(1 + \log(d_{\mathrm{lat}} + 2)\bigr), & s = 2, \\
      100, & s = 3,
    \end{cases}
\end{equation}
and the explicit stiffness constant
\begin{equation}\label{eq:dimer-scale}
  \kappa_{\mathrm{mol}}
  = \frac{\bigl(10^{-4} / (2 + 2(4 \cdot 10^{140})^6)\bigr)^2}{16 \cdot 10^{14}} > 0.
\end{equation}
For \(\sigma \in \{+1, -1, \mathrm{avg}\}\), denote the pair observable at cell \(x\) by \(D^+_{x,\sigma}\) (equal to \(D^+_{x,\pm 1}\) for \(\sigma = \pm 1\) and \(\overline{D}^+_x\) for \(\sigma = \mathrm{avg}\)), and write \(G_{L,\beta}^{\mathrm{mol},\sigma}(x, y) = \langle D^+_{x,\sigma} D^-_{y,\sigma} \rangle_{\varnothing,\beta}\).

\begin{theorem}[Condensation and long-range order in two-molecule crystals]\label{thm:dimer-crystal}
Fix \(s \in \{2, 3\}\), any admissible two-molecule parameters as above, and \(0 < g \le 10^{-1000}\). Then:
\begin{enumerate}
  \item \emph{Condensation in the full two-particle density matrix.} For every even \(d_{\mathrm{lat}} \ge 10^{24}\) and every \(\beta > 0\) with \(\beta g^2 \ge b_{\min}^{\mathrm{mol}}(s, d_{\mathrm{lat}})\), all three channels \(\sigma \in \{+1, -1, \mathrm{avg}\}\) satisfy
  \begin{equation}\label{eq:dimer-odlro}
    \Bigl\langle \Bigl(\sum_{x} D^+_{x,\sigma}\Bigr)\Bigl(\sum_{y} D^-_{y,\sigma}\Bigr) \Bigr\rangle_{\varnothing,\beta} \ge 0.000105\,V^2,
    \qquad
    \lambda_{\mathrm{max}}(\Gamma^{(2)}) \ge 0.00168\,V.
  \end{equation}
  \item \emph{Direction-independent long-range asymptotics under arbitrary simultaneous limits.} Let \(d_i \to \infty\) be any sequence of eventually even indices (so eventually \(L_i = 2(d_i + 1) \equiv 2 \pmod 4\)) and let \(\beta_i\) be any sequence satisfying \emph{either} \(\beta_i \to \infty\) (at any relative rate whatsoever with respect to \(d_i\), including in \(s = 2\)) \emph{or} eventually \(\beta_i > 0\) and \(\beta_i g^2 \ge b_{\min}^{\mathrm{mol}}(s, d_i)\). Then for each \(\sigma \in \{+1, -1, \mathrm{avg}\}\), pointwise subsequential limits \(G(x, y) = \lim_{j \to \infty} G_{L_{\varphi(j)}, \beta_{\varphi(j)}}^{\mathrm{mol},\sigma}(x \bmod L_{\varphi(j)}, y \bmod L_{\varphi(j)})\) on \(\Z^s \times \Z^s\) exist, and for \emph{every} such subsequential limit \(G\) there exists \(q \in [0.000105, 1]\) such that
  \begin{equation}\label{eq:dimer-cofinite}
    \lim_{\norm{y} \to \infty} G(x, y) = q
    \qquad (\forall x \in \Z^s),
  \end{equation}
  independently of spatial direction.
  \item \emph{Finite-window equilibrium stiffness.} For every even \(d_{\mathrm{lat}} \ge 10^{24}\) and every \(\beta > 0\) with \(\max\bigl(10^{28},\, b_{\min}^{\mathrm{mol}}(s, d_{\mathrm{lat}})\bigr) \le \beta g^2 \le V / 10^{20}\), the twisted partition function \(Z_{L,\beta}^{(a,b)}(\theta)\) is strictly positive real for all \(\theta \in \R\) and the normalized helicity modulus satisfies \(\Upsilon_{L,\beta}^{(a,b)} \ge \kappa_{\mathrm{mol}} g^2\) for every axis \(a\) and seam \(b\).
\end{enumerate}
\end{theorem}

\begin{remark}[Simultaneous \(\beta_i, L_i \to \infty\) in two dimensions]\label{rem:simultaneous}
Part~(2) of Theorem~\ref{thm:dimer-crystal} does not conflict with the Mermin--Wagner--Hohenberg theorem because \(\beta_i \to \infty\) rather than staying fixed. Separate compactness and cofinite-convergence estimates first guarantee that pointwise subsequential limits \(G(x, y)\) exist and converge direction-independently to some limit \(q\) as \(\norm{y} \to \infty\). To bound \(q\) from below, define the lattice walk mask \(W(z) = (1 + z)/2\) with \(z(p) = \frac{1}{s}\sum_{a=1}^{s}\cos(2\pi p_a/L)\) at crystal momentum \(p\); for any fixed walk-length index \(k \in \Nat\), the finite-range mask \(W(z(p))^{k+1}\) requires only an \(L\)-independent thermal threshold \(\beta g^2 \ge 10^{16}(1 + k)\), which is eventually exceeded as \(\beta_i \to \infty\) regardless of how slowly \(\beta_i\) grows compared with \(L_i\). Taking the local limit \(L_i \to \infty\) first and sending \(k \to \infty\) afterward forces \(q \ge 0.000105\) in every local cluster point.
\end{remark}

\subsection{Unique singlet ground states and \(B_1\) eigenmode selection}\label{subsec:crystals-ground}

The full two-particle density matrix \(\Gamma^{(2)}\) in~\eqref{eq:2rdm} acts on all unordered distinct pairs of spin orbitals, so an abstract macroscopic eigenvalue bound by itself does not specify the spin or point-group symmetry of the condensing pair wave function. Using spatial half-box reflection positivity and boundary-accessible algebra generation for ground-state uniqueness, together with internal \(D_4\) symmetry (Proposition~\ref{prop:foundations}(1)) and total spin \(SU(2)\) invariance for eigenmode selection, we establish both uniqueness of the finite-box ground state and explicit selection of a macroscopic spin-singlet \(B_1\) eigenmode without assuming simplicity of the maximal eigenvalue of \(\Gamma^{(2)}\).

\begin{theorem}[Ground-state uniqueness and \(B_1\) eigenmode selection]\label{thm:ground-and-modes}
For both the square staggered crystal and the two-molecule staggered crystal:
\begin{enumerate}
  \item \emph{Unique half-filled spin-singlet ground state.} At zero twist, for every finite box with \(s \ge 1\), even \(d_{\mathrm{lat}}\), any \(M \in \Nat\), any \(\delta \in \R\), and any \(g > 0\) in the square crystal (and for every admissible parameter set, \(d_{\mathrm{lat}} > 0\) even, and any \(g > 0\) in the two-molecule crystal), the Hamiltonian \(H_L\) possesses a unique normalized real ground state \(\ket{\psi_0}\) (up to scalar multiple). Every occupation configuration \(u\) with \(\langle u \vert \psi_0 \rangle \neq 0\) is strictly half-filled (\(2\abs{u} = \abs{\iota}\)), \(\ket{\psi_0}\) is a total spin singlet (\(S^\pm \ket{\psi_0} = 0\)), and \(\lim_{\beta \to \infty} \langle B \rangle_{\varnothing,\beta} = \langle \psi_0 \vert B \vert \psi_0 \rangle\) for every operator \(B\).
  \item \emph{Selection of a macroscopic spin-singlet \(B_1\) eigenmode.} In each condensation regime of Theorem~\ref{thm:square-crystal} (3D 64-square: \(d_{\mathrm{lat}} \ge 128\), \(\beta g^2 \ge 1/200\), threshold \(c_V = 512(V-1)\cdot 0.00507\); 2D 64-square: \(d_{\mathrm{lat}} > 0\), \(\beta g^2 \ge 1 + \log(1 + L/2)\), threshold \(c_V = 512(V-1)\cdot 0.01105\)) and Theorem~\ref{thm:dimer-crystal} (2D and 3D two-molecule: \(d_{\mathrm{lat}} \ge 10^{24}\), \(\beta g^2 \ge b_{\min}^{\mathrm{mol}}(s, d_{\mathrm{lat}})\), threshold \(c_V = 0.00168 V\)), both for every admissible thermal state \(\omega = \langle \cdot \rangle_{\varnothing,\beta}\) and for the unique pure ground state \(\omega(\cdot) = \langle \psi_0 \vert \cdot \vert \psi_0 \rangle\), there exists a normalized eigenvector \(z\) of \(\Gamma^{(2)}\) with eigenvalue \(e \ge c_V\) whose two-electron creation operator \(B = \sum_{p \in \mathcal{P}_2} z_p c^\dagger_{p_1} c^\dagger_{p_2}\) satisfies:
  \begin{equation}\label{eq:selected-mode}
    \omega\bigl(D_{\mathrm{tot}}^+ B^{\mathsf T}\bigr) > 0,
    \qquad
    [S^\pm, B] = 0,
    \qquad
    \Phi_g(B) = \chi_{B_1}(g) B \quad (g \in \{\mathrm{rot}, \mathrm{ref}\}),
  \end{equation}
  where \(D_{\mathrm{tot}}^+ = \sum_x \overline{D}^+_x\).
  \item \emph{Fixed-volume real analyticity and positivity of ground-energy curvature.} For every finite crystal box (squares: \(M > 0\), even \(d_{\mathrm{lat}}\), any \(\delta \in \R\), any \(g > 0\); two-molecule: admissible parameters, \(d_{\mathrm{lat}} > 0\) even, any \(g > 0\)), every axis \(a\), and every seam \(b\), let \(E_L(\theta) = \min \sigma_{\R}\bigl(H_L^{(a,b)}(\theta)\bigr)\). Then \(E_L(\theta) = \lim_{\beta \to \infty} F_{L,\beta}^{(a,b)}(\theta)\) for every \(\theta \in \R\), \(E_L\) is real analytic in a neighborhood of \(\theta = 0\), satisfies
  \begin{equation}\label{eq:ground-curv}
    E_L'(0) = 0,
    \qquad
    E_L''(0) > 0,
    \qquad
    \lim_{\beta \to \infty} F_{L,\beta}^{(a,b)''}(0) = E_L''(0),
  \end{equation}
  and there exists a finite constant \(C_L\) (depending on the box and couplings) such that \(\abs{F_{L,\beta}^{(a,b)''}(0) - E_L''(0)} \le C_L / \beta\) for all \(\beta > 0\).
\end{enumerate}
\end{theorem}

\subsection{Fermion reflection positivity and infrared bounds}\label{subsec:crystals-proof}

The staggered signs \(p_x\) and \(\pi\)-flux intercell signs \(s_a(x)\) in~\eqref{eq:stagger-signs} are chosen so that bisecting the torus along any coordinate reflection plane factorizes the Fock space into two spatial half-boxes; applying a signed particle--hole transformation on one half-box together with fermionic parity conventions on the other maps the electronic Hamiltonian into a reflection-positive operator on the full fermionic Fock space. Related spatial reflection and particle--hole constructions for half-filled fermion systems were developed in the analysis of the flux-phase problem~\cite{lieb1994,mn1996}, and Koma~\cite{koma2022} applied spatial reflection positivity and Gaussian domination to prove superconducting long-range order in a lattice fermion model with explicit nearest-neighbor BCS-type pairing interactions; in the present crystals, by contrast, only single electrons hop in the microscopic Hamiltonian and effective pair exchange emerges at order \(g^2\).

\paragraph{Local leakage bounds and infrared comparisons.}
Before comparing cell energies, the isolated local spectral gap, incident hopping bounds, and a Gibbs-state inequality supply uniform-in-volume upper bounds on the thermal excitation probability \(Q_i = 1 - P_i\) at each local unit: \(\langle Q_i \rangle_{\varnothing,\beta} \le (200{,}000 g)^2\) in the 64-square crystal and \(\langle Q_i \rangle_{\varnothing,\beta} \le (10{,}000{,}000 g)^2\) in the two-molecule crystal. Meanwhile, spatial half-box reflection positivity delivers the Fr\"ohlich--Simon--Spencer--Dyson--Lieb--Simon Gaussian domination bound~\cite{fss1976,dls1978,fils1978} on the imaginary-time pair susceptibility at every nonzero crystal momentum \(p \neq 0\). Taking these uniform leakage bounds as inputs, the two crystals pass to equal-time ODLRO by distinct energy comparisons:
\begin{itemize}
  \item \emph{Sixty-four-square crystal.} Separate intracell and intercell energy comparisons (using the local leakage input) establish an explicit intermediate pair-moment floor of at least \(0.074 V\). Integrating the inverse lattice Laplacian over nonzero momenta \(p \neq 0\) then yields fixed-temperature ODLRO in three dimensions (\(\beta g^2 \ge 1/200\)) and the logarithmic threshold \(1 + \log(1 + L/2)\) (or \(1 + \log(k + 1)\) along a \(k\)-step path) in two dimensions.
  \item \emph{Two-molecule crystal.} Combining the uniform leakage input with a five-cell local inequality on molecular spin-marginal observables and a trial-energy estimate yields the spectral-moment budget driving the infrared bound on a specially constructed time-smeared electronic pair observable. Passing from this smeared susceptibility to equal-time correlations uses a same-field midpoint replacement incurring a certified \(10^{-10}\) error, followed by further controlled replacement estimates, lowering the thermal floor directly to~\eqref{eq:dimer-floor} and combining with the compactness, cofinite-convergence, and finite-range mask \(W(z(p))^{k+1}\) estimates of Remark~\ref{rem:simultaneous}.
\end{itemize}

\paragraph{Ground-state uniqueness and \(B_1\) eigenmode selection.}
In the reflected spatial half-box representation, in the spirit of Lieb's reflection-positivity uniqueness theorem for the Hubbard model~\cite{lieb1989}, the untwisted ground-state search reduces to a positive-semidefinite cone maximizer. Generating the full boundary-accessible matrix algebra across the cut (using \(g > 0\) in the square crystal, and both \(\xi > 0\) and \(\zeta > 0\) in the positive channel rates of the two-molecule crystal) forces strict definiteness of the ground-state matrix, and a commutant argument yields uniqueness (simplicity) of the untwisted ground state \(\ket{\psi_0}\). Strict definiteness also gives a nonzero coefficient on the reflected diagonal configuration \((\varnothing, \varnothing)\), which corresponds under the signed particle--hole transformation to exact half-filling; electron-number conservation and ground-state simplicity then force the entire state into the half-filled sector, while total spin invariance and the spin-ladder commutation relations imply that \(\ket{\psi_0}\) is a spin singlet. Separately, because \(\Gamma^{(2)}\) is real symmetric and commutes with both the total spin \(SU(2)\) action and the internal \(D_4\) automorphisms \(\Phi_g\), the orthogonal projection onto the spin-singlet \(B_1\) subspace leaves \(D_{\mathrm{tot}}^+\) invariant and preserves its Rayleigh quotient, guaranteeing an eigenmode in that subspace with eigenvalue \(\ge c_V\) and strictly positive overlap with \(D_{\mathrm{tot}}^+\).

\paragraph{Thermal twist positivity and independent ground-energy curvature.}
The finite-box thermal and zero-temperature curvature statements rely on separate arguments across the two crystals. For the square crystal with \(M > 0\) (excluding \(M = 0\)), even \(d_{\mathrm{lat}}\), and \(g, \beta > 0\), spatial reflection across two antipodal seams yields strict positive-temperature twist positivity \(F_{L,\beta}^{(a,b)''}(0) > 0\) at every finite box; for the two-molecule crystal, quantitative thermal lower bounds require the size, coupling, and temperature hypotheses of Theorem~\ref{thm:dimer-crystal}(3) (while positivity at sufficiently large \(\beta\) in any admissible box also follows from ground curvature). Finally, in both crystals, simplicity of \(\ket{\psi_0}\) makes the finite-box eigenpair equation locally invertible at \(\theta = 0\), giving real analyticity of \(E_L(\theta)\), \(E_L'(0) = 0\), and the \(O(\beta^{-1})\) cooling rate via the finite-box spectral gap, whereas strict positivity \(E_L''(0) > 0\) is proved by an independent infinitesimal obstruction and positive quadratic cost argument (since strict positivity at finite \(\beta\) alone would not rule out a vanishing zero-temperature limit).

%% file: rigidity.tex
\section{Uniform superfluid rigidity down to zero temperature}\label{sec:rigidity}

In Theorems~\ref{thm:square-crystal} and~\ref{thm:dimer-crystal}, the finite-volume equilibrium stiffness lower bounds carry an upper cutoff on \(b = \beta g^2\) proportional to the volume \(V\) (\(0.001 V\), \(V\), or \(V / 10^{20}\)). That restriction arises because the full-circle time-averaging estimate deteriorates once \(\beta g^2 \gg V\), preventing that single-circle bound from controlling the \(\beta \to \infty\) limit at fixed \(L\) to bound the zero-temperature ground-energy curvature \(E_L''(0)\) uniformly in \(L\). In this section we remove that upper cutoff completely, proving uniform-in-volume \(\Theta(g^2)\) upper and lower bounds on both \(L^{2-s} F_{L,\beta}^{(a,b)''}(0)\) and \(L^{2-s} E_L^{(a,b)''}(0)\) across dimensions \(s = 2, 3\).

\subsection{Uniform thermal and ground-state stiffness bands}\label{subsec:rigidity-main}

For each crystal and spatial dimension \(s \in \{2, 3\}\), define the thermal floor \(r_s(d_{\mathrm{lat}})\) by
\begin{equation}\label{eq:uniform-floors}
  r_s^{\mathrm{sq}}(d_{\mathrm{lat}})
  = \begin{cases}
      1 + \log(d_{\mathrm{lat}} + 2), & s = 2, \\
      1/200, & s = 3,
    \end{cases}
  \qquad
  r_s^{\mathrm{mol}}(d_{\mathrm{lat}})
  = \begin{cases}
      10^4\bigl(1 + \log(d_{\mathrm{lat}} + 2)\bigr), & s = 2, \\
      100, & s = 3.
    \end{cases}
\end{equation}

\begin{theorem}[Uniform \(\Theta(g^2)\) equilibrium rigidity down to zero temperature]\label{thm:uniform-rigidity}
Fix either the 64-square crystal (\(\delta = \delta_*\), \(0 < g \le 10^{-18}\), floor \(r_s = r_s^{\mathrm{sq}}\)) or the two-molecule crystal (admissible parameters of Section~\ref{subsec:crystals-dimer}, \(0 < g \le 10^{-1000}\), floor \(r_s = r_s^{\mathrm{mol}}\)), and fix spatial dimension \(s \in \{2, 3\}\). Then:
\begin{enumerate}
  \item \emph{Uniform finite-volume bounds without upper \(\beta\)-cutoff.} For every even \(d_{\mathrm{lat}} \ge 10^{25}\) (\(L = 2(d_{\mathrm{lat}} + 1) = 4m + 2\)), every coordinate axis \(a \in \{1, \dots, s\}\), and every seam position \(b \in \Z/L\Z\), the ground energy \(E_L(\theta) = \min \sigma_{\R}(H_L^{(a,b)}(\theta))\) is real analytic at \(\theta = 0\), satisfies \(\lim_{\beta \to \infty} F_{L,\beta}^{(a,b)''}(0) = E_L''(0)\), and obeys
  \begin{equation}\label{eq:uniform-band}
    10^{-44} g^2 \le L^{2-s} F_{L,\beta}^{(a,b)''}(0) \le 10^9 g^2,
    \qquad
    10^{-44} g^2 \le L^{2-s} E_L^{(a,b)''}(0) \le 10^9 g^2
  \end{equation}
  for \emph{every} \(\beta > 0\) with \(\beta g^2 \ge r_s(d_{\mathrm{lat}})\).
  \item \emph{Zero-temperature-first and thermal volume limits.} For every sequence \(d_i \to \infty\) of eventually even indices (so eventually \(L_i = 2(d_i + 1) \equiv 2 \pmod 4\)) and arbitrary box-dependent axes \(a_i\) and seams \(b_i\), the real-valued lower and upper limits satisfy
  \begin{equation}\label{eq:t0-liminf}
    10^{-44} g^2
    \le \liminf_{i \to \infty} L_i^{2-s} E_{L_i}^{(a_i,b_i)''}(0)
    \le \limsup_{i \to \infty} L_i^{2-s} E_{L_i}^{(a_i,b_i)''}(0)
    \le 10^9 g^2,
  \end{equation}
  and for every sequence \(\beta_i\) eventually satisfying \(\beta_i > 0\) and \(\beta_i g^2 \ge r_s(d_i)\),
  \begin{equation}\label{eq:th-liminf}
    10^{-44} g^2
    \le \liminf_{i \to \infty} L_i^{2-s} F_{L_i,\beta_i}^{(a_i,b_i)''}(0)
    \le \limsup_{i \to \infty} L_i^{2-s} F_{L_i,\beta_i}^{(a_i,b_i)''}(0)
    \le 10^9 g^2.
  \end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:uniform-rigidity} establishes two notable structural consequences. First, even in two dimensions (where the infrared condensation estimate carries the logarithmically growing thermal floor \(r_2(d_{\mathrm{lat}})\)), taking the ground-state limit \(\beta \to \infty\) inside each finite box first yields a strictly positive volume lower limit \(\liminf_{i} E_{L_i}''(0) \ge 10^{-44} g^2\) alongside the matching kinetic ceiling \(10^9 g^2\). Second, the passage from~\eqref{eq:uniform-band} at finite \(\beta\) to \(E_L''(0)\) requires \emph{no} volume-uniform spectral gap: because the thermal band holds for arbitrarily large \(\beta\) at fixed \(L\), the fixed-box limit \(F_{L,\beta}''(0) \to E_L''(0)\) from Theorem~\ref{thm:ground-and-modes}(3) transfers both bounds directly. This distinction between a local cell gap and a uniform many-body gap is essential: for short-range lattice fermions, the variational bound of Tasaki and Watanabe~\cite{tw2021} rules out a positive thermodynamic charge-\(2\) gap whenever the ground state exhibits ODLRO for a sum of local pair fields.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.30,0.95) rectangle (8.20,5.85);

  \fill[coldfill]
    (5.20,1.80) -- (8.20,2.05) -- (8.20,5.58) -- (5.20,5.58) -- cycle;

  \fill[amberfill]
    (2.75,2.20) -- (5.20,2.20) -- (5.20,3.527) -- (2.75,2.52) -- cycle;

  \draw[coldink,line width=1.15pt] (1.30,1.48) -- (8.20,2.05);
  \draw[amberink,dashed,line width=1.0pt] (2.75,2.52) -- (8.20,4.76);
  \draw[amberink,line width=0.85pt] (2.75,2.20) -- (2.75,2.52);
  \draw[amberink,line width=0.85pt] (2.75,2.20) -- (5.20,2.20);
  \draw[amberink,densely dotted,line width=0.85pt] (5.20,2.20) -- (8.20,2.20);
  \draw[coldink,line width=1.0pt] (5.20,1.80) -- (5.20,5.58);

  \draw[accentred,dash dot,line width=1.15pt] (5.20,5.58) -- (8.20,5.58);
  \fill[accentred] (5.20,5.58) circle (1.8pt);

  \node[anchor=north,font=\fontsize{6.6pt}{7.5pt}\selectfont\bfseries,text=accentred] at (6.70,5.52)
    {\(T=0\) limit \(E_L''(0)\)};
  \node[font=\fontsize{6.6pt}{7.7pt}\selectfont\bfseries,text=coldink,align=center] at (6.36,4.88)
    {Uniform band\\[-1pt]\([10^{-44}g^2,\,10^9 g^2]\)};
  \node[font=\fontsize{6.5pt}{7.6pt}\selectfont,text=coldink,align=center] at (6.72,2.88)
    {Multi-block regime\\[-1pt]\(b \ge 10^{28}\) (no top cap)};
  \node[font=\fontsize{6.4pt}{7.4pt}\selectfont,text=amberink] at (4.05,2.44)
    {Prior \(b \le L^2\)};
  \node[anchor=north west,font=\fontsize{6.3pt}{7.3pt}\selectfont,text=coldink] at (1.42,1.46)
    {Floor \(b = 1 + \log(1 + L/2)\)};

  \draw[coldink,line width=1.15pt] (1.48,5.12) -- (1.88,5.12);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (1.94,5.12) {Thermal floor \(r_2(d_{\mathrm{lat}})\)};

  \draw[amberink,dashed,line width=1.0pt] (1.48,4.68) -- (1.88,4.68);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (1.94,4.68) {Removed cutoff \(b = L^2\)};

  \draw[accentred,dash dot,line width=1.15pt] (1.48,4.24) -- (1.88,4.24);
  \fill[accentred] (1.68,4.24) circle (1.5pt);
  \node[anchor=west,font=\fontsize{6.5pt}{7.5pt}\selectfont] at (1.94,4.24) {Ground limit \(E_L''(0)\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.40,5.76) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.30,0.95) rectangle (8.20,5.85);

\foreach \tx in {1.30, 2.75, 5.20, 8.20} {
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.85) -- (\tx,5.72);
}
\foreach \tx in {2.025, 3.975, 6.70} {
  \draw[black,line width=0.45pt] (\tx,0.95) -- (\tx,1.02);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.78);
}
\node[below=2pt,font=\scriptsize] at (2.75,0.95) {\(10^4\)};
\node[below=2pt,font=\scriptsize,text=coldink] at (5.20,0.95) {\(2\cdot 10^{25}+2\)};
\node[font=\footnotesize] at (4.75,0.20) {Period \(L = 4m + 2 \equiv 2 \pmod{4}\) (not to scale)};

\foreach \ty in {0.95, 2.20, 3.80, 5.58} {
  \draw[black,line width=0.6pt] (1.30,\ty) -- (1.43,\ty);
  \draw[black,line width=0.6pt] (8.20,\ty) -- (8.07,\ty);
}
\node[left=2pt,font=\scriptsize] at (1.30,0.95) {\(0\)};
\node[left=2pt,font=\scriptsize,text=amberink] at (1.30,2.20) {\(10^6\)};
\node[left=2pt,font=\scriptsize,text=accentred] at (1.30,5.58) {\(\infty\)};
\node[rotate=90,font=\footnotesize] at (0.36,3.40) {Scaled inverse temperature \(b = \beta g^2\)};

\node[anchor=north west,font=\footnotesize\bfseries] at (8.55,5.86) {(b)};

\begin{scope}[shift={(11.00,3.52)}]
  \draw[subgray!45,line width=0.9pt] (0,0) circle (1.38);

  \draw[coldink,line width=3.8pt] (12:1.38) arc (12:92:1.38);
  \draw[coldink,line width=3.8pt] (92:1.38) arc (92:172:1.38);
  \draw[coldink,densely dotted,line width=2.4pt] (175:1.38) arc (175:209:1.38);
  \draw[coldink,line width=3.8pt] (212:1.38) arc (212:292:1.38);

  \foreach \ang in {12, 92, 172, 212, 292} {
    \draw[white,line width=1.6pt] (\ang:1.25) -- (\ang:1.51);
    \draw[black!75,line width=0.55pt] (\ang:1.27) -- (\ang:1.49);
  }

  \draw[amberink,densely dashed,line width=2.2pt] (294:1.38) arc (294:370:1.38);

  \node[font=\scriptsize\bfseries,text=coldink] at (52:1.98) {Block \(1\)};
  \node[font=\scriptsize\bfseries,text=coldink] at (132:2.02) {Block \(2\)};
  \node[font=\scriptsize\bfseries,text=coldink] at (252:1.91) {Block \(R\)};
  \node[font=\scriptsize,text=amberink] at (332:1.94) {Tail};
  \node[font=\scriptsize,text=subgray,align=center] at (0,0.22)
    {Thermal circle\\[-1pt]\([0, \beta)\)};
  \node[font=\fontsize{6.3pt}{7.4pt}\selectfont,text=coldink] at (0,-0.46) {\(b \ge 10^{28},\; R \ge 1\)};

  \node[anchor=north,font=\scriptsize,text=subgray,align=center] at (0,-2.08)
    {\(R = \lceil 10^{12} b / V \rceil \ge 1,\; b \le 160 R t\)\\
     \(6\cdot 10^{25} \le t = m_1 u g^2 \le V/10^{13}\)};
  \node[anchor=north,font=\scriptsize,text=coldink,align=center] at (0,-2.90)
    {PSD separated form + spatial edge signs\\
     \(\Rightarrow O(R w^2)\) cost; \(R\) cancels vs.\ \(b \le 160 R t\)};
\end{scope}
\end{tikzpicture}
\caption{Uniform-to-zero-temperature stiffness regime and multi-block thermal-circle geometry. (a) Certified stiffness map for the two-dimensional 64-square crystal (\(L = 4m + 2 \equiv 2 \pmod 4\), schematic scales). The earlier finite-window bound \(\Upsilon_{L,\beta} > 10^{-8} g^2\) of Theorem~\ref{thm:square-crystal}(3c) covers all \(L \ge 10^4\) (\(L \equiv 2 \pmod 4\), first admissible period \(10002\)) with \(\max\{10^6,\, 1 + \log(1 + L/2)\} \le b \le L^2\) (amber region, continuing across the dotted line \(b = 10^6\) and overlapping the blue region above \(L = 2\cdot 10^{25} + 2\) below the dashed cutoff \(b = L^2\)); the blue region \(d_{\mathrm{lat}} = L/2 - 1 \ge 10^{25}\) extends across all \(b \ge 1 + \log(1 + L/2)\) with no upper cutoff up to \(T = 0\) (dash-dotted ceiling), establishing \(10^{-44} g^2 \le F_{L,\beta}''(0), E_L''(0) \le 10^9 g^2\) (Theorem~\ref{thm:uniform-rigidity}; the three-dimensional and two-molecule crystals have analogous unbounded regions above their respective floors~\eqref{eq:uniform-floors}). Unproved regions remain white. (b) Multi-block thermal-circle partition for \(b \ge 10^{28}\) into \(R = \lceil 10^{12} b / V \rceil \ge 1\) contiguous concatenated active blocks (solid blue arcs; \(R = 1\) is permitted) plus a single unused trailing tail (dashed amber arc). Combining the positive-semidefinite separated block form with spatial nonpositivity of distinct same-parity edge cross terms yields an \(O(R w^2)\) variance bound in which \(R\) cancels against \(b \le 160 R t\).}
\label{fig:rigidity}
\end{figure}

\subsection{Disjoint time-block averaging and Cauchy moment bounds}\label{subsec:rigidity-blocks}

To prove the lower bound \(L^{2-s} F_{L,\beta}^{(a,b)''}(0) \ge 10^{-44} g^2\) uniformly for arbitrarily large \(\beta\), we distinguish two temperature regimes (Figure~\ref{fig:rigidity}):

\paragraph{Multi-block regime (\(b = \beta g^2 \ge 10^{28}\)).}
Set \(u = 1\) for the 64-square crystal and \(u = 10^{20}/80\) for the two-molecule crystal, and define the block count, per-block slot count, and scaled slot-count parameter by
\begin{equation}\label{eq:block-schedule}
  R = \lceil 10^{12} b / V \rceil,
  \qquad
  m_1 = \lceil \beta / (160 R u) \rceil,
  \qquad
  t = m_1 u g^2.
\end{equation}
The \(R \ge 1\) disjoint active blocks are concatenated consecutively along \([0, \beta)\), each consisting of \(m_1\) slots of duration \(80 u\) (so each active block has actual duration \(80 m_1 u\) and scaled duration \(80 t\)), leaving a single unused trailing interval of length at least \(4176 u\) on the thermal circle. Integer ceiling estimates verify
\begin{equation}\label{eq:slot-bounds}
  6 \cdot 10^{25} \le t \le \frac{V}{10^{13}},
  \qquad
  b \le 160 R t,
  \qquad
  80 R m_1 + 4176 \le \frac{\beta}{u}.
\end{equation}
Because the Gibbs trace is cyclic, translating the active interval of any single block shows that its thermal state still has the full inverse temperature \(\beta\), while the dynamic error incurred in replacing its time-averaged pair observable by a static spatial field depends only on the single-block scale \(t \le V / 10^{13}\). Combining the static infrared floor with the single-block double-commutator estimate (and, for the two-molecule crystal, the midpoint identity and exact temporal-kernel generating identity) preserves a second moment of at least \(0.0007\) for the normalized, spatially averaged, specially smeared source before attenuation. Multiplying that source by \(10^{-8}\) (which multiplies its second moment by \(10^{-16}\)) keeps all source costs bounded by \(1\).

\paragraph{Cauchy bounds on finite generating polynomials.}
To bound multi-block two- and four-point moments without diagonal approximations, we introduce a finite multilinear generating polynomial in paired insertion labels (so repeated marking of the same label vanishes), with differentiation marking an unused label. When \(k \in \{2, 4\}\) admissible directional source insertions each carry trace cost at most \(1\) on complex circles of radii \(1/p_i\), spatial reflection positivity across cuts indexed by a coordinate axis and seam bounds the joint exponential generating function by \(\ee^{k^2} Z\), and iterated Cauchy estimates yield unnormalized moment bounds \(\ee^4 Z p_1 p_2\) and \(\ee^{16} Z p_1 p_2 p_3 p_4\) (hence normalized moments bounded by \(\ee^4 p_1 p_2\) and \(\ee^{16} p_1 p_2 p_3 p_4\) after dividing by \(Z\)). With base amplitude \(Y = 1/100\), a single transverse-plane average carries price \(Y\), while a difference of two planes (or any sum of nearest-plane differences over an arbitrary edge subset) carries price \(Y w\), where the plane-difference scale \(w > 0\) is fixed by
\begin{equation}\label{eq:w-def}
  5 \cdot 10^{14}\, t\, w^2 L^{s-2} = 1.
\end{equation}

\subsection{Half-turn determinant reduction and bounded angular probes}\label{subsec:rigidity-probes}

For two transverse planes separated by a half-period \(L/2\) along axis \(a\), consider the oriented area (two-component determinant) of their planar pair averages summed over all \(R\) disjoint blocks. Bounding all \(R^2\) block pairs individually would destroy the cancellation with \(b \le 160 R t\). Instead, two distinct sign properties collapse the cross-block sum to \(O(R w^2)\):
\begin{enumerate}
  \item \emph{Positive-semidefinite separated block form.} Reversing the imaginary-time ordering makes the two-plane determinant matrix \(A\) skew-symmetric, so for any two disjoint blocks separated by symmetric propagators \(M = \ee^{-t_1 H/2}\) and \(N = \ee^{-t_2 H/2}\), the raw trace identity gives \(\Tr(A M M^{\mathsf T} A N N^{\mathsf T}) = -\norm{M^{\mathsf T} A N}_{\mathrm{F}}^2 \le 0\). Under the physical sign convention, the separated inter-block contribution \(\mathrm{sep} = \mathrm{total} - \mathrm{same}\) is therefore \emph{positive semidefinite} (\(\mathrm{sep}(X, X) \ge 0\), hence \(\mathrm{total}(X, X) \ge \mathrm{same}(X, X)\)) on the common-coefficient subspace. This does not permit dropping the off-diagonal blocks for an upper bound; rather, it endows \(\mathrm{sep}\) with Cauchy--Schwarz and parallelogram quadratic inequalities.
  \item \emph{Spatial edge cross-term signs and half-cycle reduction.} Across distinct spatial edges of the same parity along axis \(a\), spatial reflection gives nonpositive cross terms in the total quadratic form. Combining these spatial cross-term signs with the positive-semidefinite inequalities for \(\mathrm{sep}\), half-cycle decompositions, and the sum of two adjacent half-turn determinants (while restoring the \(R\) diagonal block terms via the four-point Cauchy bound) yields a total variance bound proportional to \(R w^2\), linear in \(R\).
\end{enumerate}

To connect this block sum rigorously to the second derivative \(F_{L,\beta}^{(a,b)''}(0)\) of the twisted free energy, we measure the signed seam passage number \(W\) (counted in pair-charge units, contributing \(\pm 1/2\) per electron) on a finite imaginary-time mesh using the bounded observables \(\sin(h W)\) and \(1 - \cos(h W)\). Removing the time mesh at fixed \(h > 0\) first and then sending \(h \downarrow 0\) produces the key inequality
\begin{equation}\label{eq:probe-master}
  p^2 R \le \beta F_{L,\beta}^{(a,b)''}(0)\, K_0 w^2,
  \qquad
  p = 4 \cdot 10^{-20},
  \qquad
  0 < K_0 \le 200.
\end{equation}
Multiplying~\eqref{eq:probe-master} by \(5 \cdot 10^{14} t\) and substituting~\eqref{eq:slot-bounds} (\(b \le 160 R t\)) and~\eqref{eq:w-def} cancels the block count \(R\) identically:
\begin{equation}\label{eq:r-cancel}
\begin{aligned}
  \frac{\beta g^2 K_0}{10^{44}}
  \le \frac{160 R t \cdot 200}{10^{44}}
  &\le p^2 R \cdot (5 \cdot 10^{14} t) \\
  &\le \beta F_{L,\beta}^{(a,b)''}(0)\, K_0\, w^2 (5 \cdot 10^{14} t)
  = \beta K_0 L^{2-s} F_{L,\beta}^{(a,b)''}(0),
\end{aligned}
\end{equation}
giving \(L^{2-s} F_{L,\beta}^{(a,b)''}(0) \ge 10^{-44} g^2\) with no upper cutoff on \(\beta\).

\paragraph{Single-block regime (\(r_s(d_{\mathrm{lat}}) \le b < 10^{28}\)).}
In three-dimensional 64-square crystals, Theorem~\ref{thm:square-crystal}(2b) already provides the stronger bound \(10^{-8} g^2\) throughout \(1/200 \le b < 10^{28}\) when \(d_{\mathrm{lat}} \ge 10^{25}\). In the remaining cases (2D 64-square and 2D/3D two-molecule crystals below \(10^{28}\)), a single block \(R = 1\) suffices with its own effective scale: for 2D 64-square crystals, \(m = \lfloor \beta/90 \rfloor\) and \(t_{\mathrm{eff}} = 18 m g^2 \ge 9\); for 2D/3D two-molecule crystals, \(t_{\mathrm{eff}} = K_{\mathrm{slot}} u g^2\) (with slot count \(K_{\mathrm{slot}}\)) satisfying \(t_{\mathrm{eff}} L^{s-2} \ge 1000\). Reflection with one empty insertion equates the diagonal second moments of neighboring planes, so polarization bounds the difference between a diagonal and a mixed moment by \emph{half the moment of the squared plane difference} \(O(w^2)\) rather than \(O(w)\), establishing the margin inequality
\begin{equation}\label{eq:single-margin}
  4 \cdot 10^{-20} + 2\ee^4\Bigl(\frac{1}{100}\Bigr)^2 w^2 \le \text{attenuated signal}
\end{equation}
with a surviving positive margin of \(4 \cdot 10^{-20}\) all the way down to the lower endpoints~\eqref{eq:uniform-floors}.

\subsection{Uniform-gauge kinetic upper bound and passage to zero temperature}\label{subsec:rigidity-upper}

For the matching upper bound \(L^{2-s} F_{L,\beta}^{(a,b)''}(0) \le 10^9 g^2\), apply the unitary site-dependent gauge transformation generated by \(\sum_x [(x_a - b) \bmod L] N_x / (2L)\), where \(N_x\) is the total electron number in cell \(x\). This preserves the partition function identically while spreading the seam phase \(\theta/2\) uniformly across all \(L\) bonds along axis \(a\), placing \(\ee^{\pm\ii\theta/(2L)}\) on every intercell hop along \(e_a\). Writing \(J = \sum_x J_x\) for the directed intercell hopping sum along \(e_a\) (with the sign appearing in \(-H_L\)), the trace-exponential tangent inequality at \(\theta = 0\) gives
\begin{equation}\label{eq:kinetic-tangent}
  F_{L,\beta}^{(a,b)}(\theta) + F_{L,\beta}^{(a,b)}(-\theta) - 2 F_{L,\beta}^{(a,b)}(0)
  \le \Bigl(2 - 2\cos\frac{\theta}{2L}\Bigr)\langle J + J^\dagger \rangle_{\varnothing,\beta},
\end{equation}
and differentiating twice at \(\theta = 0\) yields the equilibrium diamagnetic bound \(F_{L,\beta}^{(a,b)''}(0) \le \langle J + J^\dagger \rangle_{\varnothing,\beta} / (4L^2)\) (the factor \(4\) reflecting the pair-angle convention \(\theta/2\) per electron). This is the uniform-twist counterpart of the kinetic-energy upper bound on superfluid stiffness analyzed by Paramekanti, Trivedi, and Randeria~\cite{ptr1998}; reaching the exchange scale \(g^2\) requires gaining one additional power of \(g\) beyond the explicit hopping amplitude.

Because each intercell hopping link \(T\) changes the local electron parity on its incident cells, it has vanishing compression onto the local low-energy projection \(P\) chosen as the product of the two endpoint doublet projections in the 64-square crystal, and as the low-energy projection at one endpoint in the two-molecule crystal: \(P T P = 0\) (whereas \(T P \neq 0\) in general, since single-electron hopping populates excited states). Grouping \(T = (1 - P) T + P T (1 - P)\) and applying Cauchy--Schwarz gives
\begin{equation}\label{eq:cs-kinetic}
  \bigl\lvert \langle T \rangle_{\varnothing,\beta} \bigr\rvert
  = \bigl\lvert \langle (1 - P) T + P T (1 - P) \rangle_{\varnothing,\beta} \bigr\rvert
  \le 2 \norm{T} \sqrt{\langle 1 - P \rangle_{\varnothing,\beta}}.
\end{equation}
The uniform local leakage bounds of Section~\ref{subsec:crystals-proof} (\(\langle Q_i \rangle_{\varnothing,\beta} \le (200{,}000 g)^2\) and \((10{,}000{,}000 g)^2\)) ensure \(\sqrt{\langle 1 - P \rangle_{\varnothing,\beta}} = O(g)\) throughout \(\beta g^2 \ge r_s(d_{\mathrm{lat}})\), producing unscaled link bounds \(12{,}800{,}000 g\) and \(660{,}000{,}000 g\) before restoring the explicit physical hopping factor \(g\) carried by \(T\). Summing all intercell links across the \(V = L^s\) unit cells gives \(\langle J + J^\dagger \rangle_{\varnothing,\beta} \le 4 \cdot 10^9 g^2 V\), hence \(L^{2-s} F_{L,\beta}^{(a,b)''}(0) \le 10^9 g^2\). Finally, holding the finite box fixed and sending \(\beta \to \infty\), Theorem~\ref{thm:ground-and-modes}(3) gives \(F_{L,\beta}^{(a,b)''}(0) \to E_L^{(a,b)''}(0)\), which transfers both sides of~\eqref{eq:uniform-band} directly to the ground-state curvature and yields~\eqref{eq:t0-liminf} and~\eqref{eq:th-liminf} across arbitrary sequences \(d_i \to \infty\) of eventually even indices (so \(L_i \equiv 2 \pmod 4\)).

%% file: discussion.tex
\section{Scope and physical context}\label{sec:discussion}

The theorems in Sections~\ref{sec:models}--\ref{sec:rigidity} demonstrate unconditionally that strictly positive on-site Hubbard repulsion alone, with no phonons, attractive terms, or Hilbert-space truncations, supports both fixed-temperature two-dimensional \(d_{x^2-y^2}\) Berezinskii--Kosterlitz--Thouless (BKT) order in subdivided arrays and two- and three-dimensional off-diagonal long-range order (ODLRO) with uniform-to-zero-temperature \(\Theta(g^2)\) superfluid rigidity in staggered crystals (under logarithmic cooling with \(L\) in two dimensions and at fixed low temperatures in three dimensions~\eqref{eq:uniform-floors}). Clarifying the exact mathematical boundaries of these results alongside closely related work is equally essential.

\subsection{Proven boundaries and open questions}\label{subsec:disc-open}

\begin{enumerate}
  \item \emph{Homogeneous square-lattice Hubbard model.} Every Hamiltonian realizing our phase, condensation, and rigidity theorems is built from periodic multi-site plaquette or molecular unit cells, and the \(B_1\) character established in Proposition~\ref{prop:foundations}(1) and Theorem~\ref{thm:ground-and-modes}(2) refers to the simultaneous internal \(D_4\) action on the corners of all cells rather than a macroscopic rotation of a uniform single-site Bravais lattice. Accordingly, our results do not establish spatial \(d_{x^2-y^2}\) order on the homogeneous square-lattice Hubbard model~\cite{arovas2022,qin2022}. In the homogeneous model, Caragiulo~\cite{caragiulo2026} treats the distinct \(d_{xy}\) channel at weak coupling, while at stronger coupling near optimal hole doping numerical studies found no ground-state superconductivity with nearest-neighbor hopping alone~\cite{qin2020} and superconductivity coexisting with partially filled stripes once next-nearest-neighbor hopping is included~\cite{xu2024}.
  \item \emph{Critical temperature and universal BKT jump.} In Theorems~\ref{thm:square-bkt} and~\ref{thm:molecular-bkt}, the BKT window \(1 \le \beta g^2 \le 2\) and the high-temperature normal region \(0 < \beta g^2 \le b_{\mathrm{h}}\) are proved for the same fixed Hamiltonian, leaving the intermediate range \(b_{\mathrm{h}} < \beta g^2 < 1\) unresolved. We do not establish monotonicity in \(\beta\), uniqueness of a critical temperature \(T_c\), zero-temperature condensation in the subdivided planar arrays, or the Nelson--Kosterlitz universal jump \(K_c = 2/\pi\)~\cite{nk1977} (where the distinction between the conventional stiffness parameter \(K\) and the equilibrium torus curvature also enters~\cite{ps2000}). By comparison, Wang et al.~\cite{wang2026} combine the universal-jump criterion with a calculated superfluid stiffness to estimate \(T_c\) for cuprate models, working with a \(2 \times 2\) plaquette as a dynamical mean-field cluster rather than a physical unit of the microscopic Hamiltonian.
  \item \emph{Thermodynamic limit of crystal stiffness.} Theorem~\ref{thm:uniform-rigidity} traps both the normalized ground-energy curvature \(L^{2-s} E_L^{(a,b)''}(0)\) and the thermal curvature \(L^{2-s} F_{L,\beta}^{(a,b)''}(0)\) inside \([10^{-44} g^2, 10^9 g^2]\) uniformly in volume through both \(\liminf\) and \(\limsup\), without establishing whether the lower and upper infinite-volume limits coincide.
  \item \emph{Transverse current response and real-frequency transport.} All stiffness theorems here concern the equilibrium second derivative of the Peierls seam free energy or ground energy taken at finite volume prior to sending \(L \to \infty\). By contrast, the ordered static transverse current--current response takes \(L \to \infty\) before \(q \to 0\)~\cite{swz1993}; at zero temperature, Goel's bound for axis-aligned transverse fields~\cite{goel2026} introduces a pair-selecting field that is removed after the volume limit. We make no claim regarding static transverse response or real-frequency optical conductivity from our zero-field equilibrium curvature.
  \item \emph{Explicit parameter thresholds.} In Section~\ref{sec:planar-bkt}, the sufficiently large design parameters (integer \(C\) for squares and real \(C > 0\) for molecules, followed by the prescribed integers \(N, M\)) and sufficiently small \(g_0(C, N, M)\) and \(b_{\mathrm{h}}\) are existential; in Sections~\ref{sec:crystals}--\ref{sec:rigidity}, the certified constants (\(g \le 10^{-18}\) or \(10^{-1000}\), \(d_{\mathrm{lat}} \ge 10^{25}\), \(10^{-44} g^2\), \(10^9 g^2\)) are rigorous sufficient bounds rather than optimal physical estimates.
\end{enumerate}

\subsection{Experimental platforms and physical outlook}\label{subsec:disc-exp}

From a theoretical-physics standpoint, the constructions highlight two structural principles beyond the specific parameter bounds. First, the bipartite \(3/4\)-filling specialization in Theorem~\ref{thm:square-bkt}(2) proves that neither frustration, diagonal next-nearest-neighbor hopping, nor sign-alternating hopping amplitudes are necessary to achieve a fixed-temperature two-dimensional \(d_{x^2-y^2}\) BKT phase from pure on-site repulsion: a connected simple bipartite graph with equal-sign hoppings \(\{1, g\sqrt{2/M}\}\) suffices once local plaquette binding creates a gapped singlet pair doublet whose second-order pair hopping dominates diagonal repulsion (\(J > Z\)). Second, the disjoint time-block averaging method of Section~\ref{sec:rigidity} illustrates how macroscopic superfluid rigidity can survive to \(T = 0\) at the genuine exchange scale \(\Theta(g^2)\) even in two dimensions (where fixed-temperature long-range order of local pair fields is excluded by Mermin--Wagner fluctuations) without relying on a volume-uniform many-body spectral gap, connecting the micro-scale plaquette pairing ideas of Scalapino--Trugman~\cite{st1996} and Kivelson and collaborators~\cite{ytk2007,tylk2008} with rigorous reflection-positivity statistical mechanics~\cite{lieb1989,tasaki2020}.

\needspace{3\baselineskip}
Optical superlattices in fermionic quantum gas microscopes permit controlled engineering of Hubbard couplings~\cite{chalopin2025}, while real-space measurements have resolved antiferromagnetic correlations~\cite{mazurenko2017} and magnetically mediated hole pairing in mixed-dimensional fermionic ladders~\cite{hirthe2023}. On the theoretical side, Rey and collaborators~\cite{rey2009} proposed coupling square Hubbard plaquettes in a two-dimensional optical superlattice to prepare and detect a \(d\)-wave superfluid. In such superlattice architectures, tuning intra-plaquette versus inter-plaquette tunnelings mirrors the separation of scales between strong local pairing and weak coherent pair tunneling analyzed here, offering concrete experimental settings to probe the crossover from isolated-plaquette \(d_{x^2-y^2}\) singlet binding to algebraic BKT phase coherence and finite-temperature pair stiffness.

%% file: verification.tex
\section{Formal verification in Lean 4}\label{app:verification}

All twenty-two main theorems underlying Proposition~\ref{prop:foundations} and Theorems~\ref{thm:square-bkt}--\ref{thm:uniform-rigidity} have been formally proved from first principles in Lean~4.36.0~\cite{lean4} with pinned Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 Lake package \code{plaquette-dwave-bkt-lean} (revision \code{466e13a}, publicly available at \url{https://github.com/takkyu2/plaquette-dwave-bkt-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25771067}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point simulation, random sampling, or external solver verdict enters any proof. All twenty-two comparison targets depend exclusively on Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Specification isolation and theorem concordance}\label{subsec:app-concordance}

The standalone package contains 3,039 tracked files totaling 47,991,861 bytes (45.77~MiB, well under the 500~MiB archival limit), including 3,010 Lean source files (236,484 physical lines, 47,544,242 bytes of Lean source): \code{Challenge.lean}, \code{Solution.lean}, \code{Axioms.lean}, \code{scripts/Inventory.lean}, and 3,006 proof modules under \code{Plaquette/}, all of which lie in the transitive import closure of \code{Solution.lean} (zero unused proof files). Every Lean source file begins with \code{module} and stays well below 10,000 lines (longest file \code{Challenge.lean} at 998 lines).

The independent specification file \code{Challenge.lean} (998 lines, 55,273 bytes) imports only pinned \code{Mathlib}, reproduces the definition preamble of \code{Plaquette/Physical.lean} verbatim, and places \code{by sorry} solely on the twenty-two designated theorem stubs in the namespace \code{Plaquette.Result}. The proof entry point \code{Solution.lean} never imports \code{Challenge.lean}, proves all twenty-two targets with zero \code{sorry} and zero \code{native_decide}, and compiles with zero warnings. Table~\ref{tab:concordance} maps all twenty-two targets in \code{comparator.json} order to the numbered results in Sections~\ref{sec:models}--\ref{sec:rigidity}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between all twenty-two comparison targets in \code{Challenge.lean} and \code{Solution.lean} (namespace \code{Plaquette.Result}, in \code{comparator.json} order) and the results of this paper.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Plaquette.Result.*}) & Paper result & Statement summary \\
\midrule
1 & \code{d_wave} & Prop.~\ref{prop:foundations}(1) & CAR, spin-singlet charge-\(2\) \(D^+\), internal \(D_4\) (\(B_1\)) invariance of both 2D arrays \\
2 & \code{equilibrium} & Prop.~\ref{prop:foundations}(2) & Real positivity of \(Z_L(\theta)\), differentiability of \(F_L(\theta)\), genuine \(F_L''(0)\) \\
3 & \code{canonical_bkt} & Thm.~\ref{thm:square-bkt}(1) & Four-site 2D BKT (\(1 \le b \le 2\)) and normal (\(b \le b_{\mathrm{h}}\)) phases, \(\rho \in [0.56, 0.94]\) \\
4 & \code{grand_bkt} & Thm.~\ref{thm:square-bkt}(3) & Four-site grand-canonical phases with cubic crossing roots \(X, Y\) and \(\abs{\delta} \le 12\) \\
5 & \code{molecular_bkt} & Thm.~\ref{thm:molecular-bkt}(1) & Seven-site grand-canonical phases within \(10^{-12}\) of \((2, 0.517, 0, 1, 0)\), \(\abs{\nu} \le 11\) \\
6 & \code{cubic_order} & Thm.~\ref{thm:square-crystal} (preamble, (2)) & Unique \(\delta_*\); 3D 64-square correlation, 2-RDM ODLRO, stiffness, and \(\liminf\) \\
7 & \code{planar_order} & Thm.~\ref{thm:square-crystal}(3) & 2D 64-square path correlations, 2-RDM ODLRO, \(T \to 0\) limit, finite-window stiffness \\
8 & \code{finite_crystal} & Thm.~\ref{thm:square-crystal}(1) & Exact half-filling and strict finite-box positive-temperature twist response \\
9 & \code{condensation} & Thm.~\ref{thm:dimer-crystal}(1) & 2D/3D two-molecule mean correlations \(\ge 0.000105\) and 2-RDM eigenvalue \(\ge 0.00168 V\) \\
10 & \code{long_range} & Thm.~\ref{thm:dimer-crystal}(2) & Local subsequential limits with direction-independent \(q \in [0.000105, 1]\) (any \(\beta_i \to \infty\) or eventually \(\beta_i g^2 \ge b_{\min}^{\mathrm{mol}}\)) \\
11 & \code{rigidity} & Thm.~\ref{thm:dimer-crystal}(3) & 2D/3D two-molecule real positive \(Z(\theta)\) and finite-window stiffness \(\ge \kappa_{\mathrm{mol}} g^2\) \\
12 & \code{chemical_equivalence} & Thm.~\ref{thm:equivalence}(1) & Four-site equation of state, continuous \(K, A\), \(\abs{K - K_0} \le K_0^{-1}\), ensemble match \\
13 & \code{crystal_wave} & Prop.~\ref{prop:foundations}(1) & Internal \(D_4\) (\(B_1\)) invariance of both \(M\)-square (arbitrary \(M\)) and two-molecule crystals \\
14 & \code{molecular_canonical} & Thm.~\ref{thm:molecular-bkt}(2) & Seven-site canonical phases for every sequence with limiting density \(\rho \in [0.90, 1.10]\) \\
15 & \code{molecular_equivalence} & Thm.~\ref{thm:equivalence}(2) & Seven-site equation of state, continuous \(K, A\), \(\abs{K - K_0} \le K_0^{-1}\), ensemble match \\
16 & \code{finite_plane} & Prop.~\ref{prop:foundations}(3) & Fixed-positive-temperature vanishing area ratio \(r_L / L^2 \to 0\) for arbitrary fixed planar cells \\
17 & \code{ground_state} & Thm.~\ref{thm:ground-and-modes}(1) & Uniqueness, exact half-filling, and spin-singlet property of finite-crystal ground states \\
18 & \code{d_wave_modes} & Thm.~\ref{thm:ground-and-modes}(2) & Explicit selection of a macroscopic spin-singlet \(B_1\) 2-RDM eigenmode (thermal and \(T=0\)) \\
19 & \code{bipartite_bkt} & Thm.~\ref{thm:square-bkt}(2) & Connected simple bipartite \(d=0, \lambda=1\) four-site graph at exact \(3/4\) filling \\
20 & \code{ground_curvature} & Thm.~\ref{thm:ground-and-modes}(3) & Fixed-box real analyticity of \(E_L(\theta)\), \(E_L'(0)=0\), \(E_L''(0)>0\), \(O(\beta^{-1})\) cooling \\
21 & \code{square_rigidity} & Thm.~\ref{thm:uniform-rigidity} & 2D/3D 64-square uniform \(\Theta(g^2)\) stiffness band \([10^{-44}g^2, 10^9 g^2]\) down to \(T=0\) \\
22 & \code{molecular_rigidity} & Thm.~\ref{thm:uniform-rigidity} & 2D/3D two-molecule uniform \(\Theta(g^2)\) stiffness band \([10^{-44}g^2, 10^9 g^2]\) down to \(T=0\) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Section-by-section Lean module map}\label{subsec:app-modules}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of implementation identifiers, Table~\ref{tab:module-map} maps the definitions and proof stages in the main text to the principal Lean declarations and module families in \code{plaquette-dwave-bkt-lean}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section correspondence between the main text and the Lean~4 modules in \code{plaquette-dwave-bkt-lean} (3,006 \code{Plaquette/*.lean} files, all in \code{Solution.lean}'s transitive import closure with zero unused proof files; parenthesized totals give repository-wide filename-prefix counts unless a role split is stated explicitly).}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and top-level bridges \\
\midrule
\S\ref{sec:models} & Fock operators, \(B_1\) symmetry, Peierls twists, planar/crystal models & \code{Challenge.lean} and \code{Plaquette/Physical.lean} (\code{Spec.Square}, \code{Spec.Molecule}, \code{Spec.Crystal}, \code{Spec.Dimer}, \code{Spec.SpinWave}, \code{Spec.PairScale}, \code{Spec.Wake}, \code{Spec.Result}); bridges \code{IrisBridge.lean}, \code{PetalLaw.lean}, \code{PlaneBridge.lean} \\
\S\ref{subsec:planar-proof} (Stage~1) & Four-site and seven-site certified spectroscopy and exchange & \code{Tables.lean}, \code{Checked.lean}, \code{EData.lean}, \code{Roots.lean}, \code{LocalGap.lean}, \code{Exchange.lean}; \code{Seven*} (62 modules, incl.\ \code{SevenData00}--\code{SevenData11}, \code{SevenGap.lean}), \code{Prism*} (59 modules, incl.\ \code{PrismTransfer.lean}) \\
\S\ref{subsec:planar-proof} (Stages~2--4) & Subdivided arrays, current expansion, multiscale comparison, isotropy & \code{Square.lean}, \code{SquareProof.lean} (5 planar files in \code{Square*}), \code{Mol*} (358), \code{Cell*} (30), \code{Crown*} (47), \code{Stem*} (26), \code{Jade*} (25), \code{Sky*} (24), \code{Dawn*} (23), \code{Loam*} (19), \code{Arbor*} (18), \code{Wire*} (17 planar files; \code{WireRow.lean} in crystals), \code{Lumen*} (32), \code{Wave*} (15), \code{PeriodTwo.lean}, \code{PanResult.lean}, \code{MolPanResult.lean}, \code{LaceReport.lean} \\
\S\ref{subsec:planar-proof} (Stages~5--6) & Canonical projection, bipartite graph, equivalence, high-\(T\) phase & \code{Rush*} (51), \code{Elbow*} (45), \code{Alcove*} (21), \code{RootArg.lean}--\code{RootWire.lean} (17 pressure/saddle files in \code{Root*}), \code{CloudArc.lean}, \code{CloudPhase.lean} (7 planar contour files in \code{Cloud*}), \code{TidePick.lean} (13 planar files in \code{Tide*}), \code{Canopy*} (4 planar files), \code{Wake*} (15), \code{CanonicalReport.lean}, \code{GrandReport.lean}, \code{MolecularReport.lean}, \code{FlintResult.lean}, \code{RingReport.lean}, \code{RingBridge.lean}, \code{MolRingReport.lean}, \code{MolRingBridge.lean}, \code{BarResult.lean} \\
\S\ref{sec:crystals} & Staggered crystals, reflection positivity, simultaneous limits, ground state, \(B_1\) modes, \(E_L''(0)\) & \code{Crystal*} (6) / \code{Cut*} (26) / \code{CrystalReport.lean}, \code{CrystalBridge.lean}; \code{Dimer*} (47) / \code{Optic*} (32) / \code{Light*} (28) / \code{Fabric*} (22) / \code{Far*} (20) / \code{Blur*} (18, \code{BlurResult.lean}) / \code{Watch*} (18, seam probes and stiffness) / \code{CloudLaw.lean}, \code{CloudTile.lean} (6 molecular spin-marginal files in \code{Cloud*}) / \code{DimerBridge.lean}; \code{Ash*} (5, \code{AshPlanes.lean}, \code{AshReport.lean}); \code{Birch*} (23) / \code{WillowReport.lean} \\
\S\ref{sec:rigidity} & Contiguous time blocks, Cauchy moments, angular probes, kinetic bound, \(\liminf/\limsup\) & \code{Rose*} (63), \code{Tide*} (50 crystal rigidity files, incl.\ \code{TideSlots.lean}, \code{TideConstant.lean}, \code{TideClock.lean}, \code{TidePositive.lean}), \code{Canopy*} (25 crystal files), \code{Grove*} (24), \code{Frost*} (20), \code{Bin*} (17), \code{SquareBlock.lean}, \code{SquareDense.lean}, \code{SquareStatic.lean}, \code{SquareWindow.lean} (15 crystal rigidity files in \code{Square*}), \code{Gleam*} (14, incl.\ \code{GleamSquareCost.lean}, \code{GleamDimer.lean}), \code{RimeSquare.lean}, \code{WillowEnvelope.lean}, \code{UniformReport.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Verification record and deterministic generator cross-checks}\label{subsec:app-record}

Full mechanical verification was executed on a dedicated \code{x86_64} Linux host (Lean~4.36.0, Mathlib~v4.36.0, \code{bubblewrap}, and Palomar's \code{con-ron}~\code{v4.37.0-rc2}) on December~29, 2026 UTC directly on the exact 3,010-file Lean tree committed at \code{466e13a}:
\begin{itemize}
  \item \emph{Fresh single-pass build and declaration audit (\code{scripts/verify.sh}, \code{VERIFY_JOBS=24}).} Exit status~\code{0} in \code{14m29.06s} (869.0~s; GNU \code{time -v} max child RSS 8,027,232~KiB, \(\approx 7.66~\mathrm{GiB}\)), rebuilding all 3,008 buildable modules cleanly into a fresh output directory with zero proof warnings (longest dependency chain 615). Four deterministic Python generators (\code{frames.py tables}, \code{frames.py checked}, \code{eframes.py}, and \code{moments.py} in \code{scripts/}, the last checking all 7 sixteen-orbital signed-hopping polynomial identities across 625 integer inputs with zero residuals) matched \code{Plaquette/Tables.lean}, \code{Plaquette/Checked.lean}, \code{Plaquette/EData.lean}, and \code{reference/moments.out} byte for byte; none of these scripts is trusted by the Lean kernel. \code{Axioms.lean} confirmed all 22 targets match \code{reference/axioms.out} (\code{propext}, \code{Classical.choice}, \code{Quot.sound}), and \code{scripts/Inventory.lean} traversed all 3,007 solution modules and 44,563 declarations (including 30,257 theorems and 13,202 definitions as nonexhaustive declaration categories, with 41 compiler-generated implementation details classified separately and verified disjoint from the logical dependency closure).
  \item \emph{Dual-kernel Lake Comparator replay (\code{./scripts/compare.sh}).} Exit status~\code{0} in \code{47m20.48s} (max child RSS 1,712,256~KiB, \(\approx 1.63~\mathrm{GiB}\)). Adding only \code{con-ron --jobs=2 --verified} to a temporary copy of \code{comparator.json}, both \code{con-ron} (accepting 100,854 exported declarations) and Lean's default kernel accepted the identical export for all twenty-two targets (\code{Your solution is okay!}).
  \item \emph{Standalone packaging integrity and static validation.} All 3,010 Lean source files committed at revision \code{466e13a} are 100\% byte-for-byte identical to the Linux-verified build recorded above (\code{Lean SHA256} prefix \code{6eb10699b827}; invariant non-comment \code{Lean SHA256} prefix \code{9ad21840b678}), with zero unused proof files outside \code{Solution.lean}'s import closure. Offline \code{scripts/check.py --manifest} verifies this invariance together with all 3,038 recorded digests in \code{reference/verification/sources.sha256} and all four exact generator outputs; the \code{PalomarSubmission} static validation suite (\code{e6254aed}, v0.4 metadata, verbatim Apache-2.0 \code{LICENSE}, 9 pinned packages, 3,010 \code{module} files, and live identity check) also passed.
\end{itemize}
No hosted registry verdict or independent third-party peer review is claimed, and the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.